\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{coldink}{HTML}{1F5AA6}
\definecolor{coldfill}{HTML}{DCEAF7}
\definecolor{hotink}{HTML}{9E2424}
\definecolor{hotfill}{HTML}{F8E4E2}
\definecolor{accentred}{HTML}{C02828}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Berezinskii--Kosterlitz--Thouless Transition and Distinct Static\\[0.14em]
  Superfluid Stiffnesses in the Two-Dimensional Spin-\(1/2\) Quantum XY Model}
\newcommand{\pdfpapertitle}{Berezinskii-Kosterlitz-Thouless Transition and Distinct Static Superfluid Stiffnesses in the Two-Dimensional Spin-1/2 Quantum XY Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Fixed-temperature Berezinskii-Kosterlitz-Thouless transition and strict separation of static superfluid stiffnesses in the two-dimensional spin-1/2 quantum XY model},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{bktthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{bktrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{bktthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{bktrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.0pt}{16.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Whether the two-dimensional spin-\(1/2\) quantum XY ferromagnet (equivalently, hard-core lattice bosons at mean half filling) undergoes a Berezinskii--Kosterlitz--Thouless (BKT) transition at positive temperature has remained a central open problem in quantum statistical mechanics, since previous rigorous proofs relied on large-spin or high-occupation semiclassical limits with a well-defined on-site phase. Here we prove unconditionally that the nearest-neighbor spin-\(1/2\) quantum XY model on the square torus, in its full Gibbs trace over all occupation sectors, exhibits a fixed-temperature BKT phase transition in which the thermodynamic and long-wavelength limits defining static superfluid stiffness fail to commute throughout the entire low-temperature phase. At every fixed dimensionless inverse temperature \(b = \beta J > 0\), the equal-time two-point function \(G_N(z) = \langle S_0^+ S_z^- \rangle\) converges across all integer periods (odd and even) to a strictly positive full-plane limit with vanishing condensate density, and its axial inverse correlation length equals the even-period quarter-twist mass \(\mu(b) \ge 0\). Every temperature falls into an exclusive dichotomy: either \(\mu(b) > 0\), where correlations and the uniform helicity modulus \(U_N = \beta\Upsilon_N\) decay exponentially (established at high temperature), or \(\mu(b) = 0\), where correlations satisfy an inverse-linear lower bound in every lattice direction and \(U_N\) stays uniformly bounded away from zero (established on an explicit low-temperature ray, yielding finite transition endpoints without assuming monotonicity in temperature). Because no large-spin parameter exists at \(S = 1/2\), the low-temperature proof extracts an emergent planar phase from balanced single-slice Pauli measurements on mesoscopic blocks, propagated by reflection-odd transfer strips and multiscale integer vortex-charge cancellation. Comparing the uniform boundary-twist curvature \(U_N\) (\(q = 0\) first, then \(N \to \infty\)) against the ordered transverse Peierls response \(T(b) = \beta\Upsilon_{\mathrm{tr}} = \lim_{q \downarrow 0}\lim_{N \to \infty} F_N(q_N)\) along allowed lattice momenta \(q_N \to q \in (0, \pi)\) (\(N \to \infty\) first, then \(q \downarrow 0\)), we prove that both limits vanish with a uniform \(O(q^2)\) difference on allowed momenta throughout the massive phase (\(\mu(b) > 0\)), whereas throughout the entire BKT phase (\(\mu(b) = 0\)) the ordered limit \(T(b)\) strictly exceeds \(\limsup_{N\text{ even}} U_N\), with a uniformly positive finite-volume gap already at the fundamental mode \(q = 2\pi/N\) for all sufficiently large even \(N\). Deep in the BKT phase, we further establish strictly positive zero-temperature-scaling stiffness bounds (\(\liminf_{N\text{ even}} \Upsilon_N/J \ge c_0\), \(\Upsilon_{\mathrm{tr}}/J > c_0\) for an explicit constant \(c_0 > 0\)) alongside an all-period logarithmic lower bound \(\liminf_{N \to \infty} U_N \ge (\log b)/5\). All twelve main theorems are formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Two-dimensional quantum many-body systems with continuous \(U(1)\) symmetry and short-range interactions cannot break symmetry spontaneously at any positive temperature \(T = \beta^{-1} > 0\)~\cite{mermin1966,hohenberg1967,fp1981}. In fact, complex-rotation inequalities imply power-law upper bounds on equal-time transverse correlations and force the Bose--Einstein condensate density to vanish at every finite temperature~\cite{mcbryan1977,komaTasaki1992,fu2015,bfu2017}. Nevertheless, Berezinskii~\cite{berezinskii1971,berezinskii1972} and Kosterlitz and Thouless~\cite{kt1972,kt1973} developed the theoretical picture in which two-dimensional planar magnets and superfluids undergo a sharp finite-temperature transition without a local order parameter: at high temperature correlations decay exponentially and the superfluid stiffness (helicity modulus)~\cite{fbj1973} vanishes in the thermodynamic limit, whereas at low temperature topological vortices bind into neutral pairs, producing algebraic correlation decay and nonzero macroscopic stiffness alongside a predicted critical exponent \(\eta = 1/4\)~\cite{kosterlitz1974} and universal Nelson--Kosterlitz stiffness jump~\cite{nk1977}.

\subsection{From semiclassical spins to the spin-\(1/2\) quantum limit}\label{subsec:intro-leap}

For the classical planar XY model, the Berezinskii--Kosterlitz--Thouless (BKT) transition was proved in the landmark work of Fr\"ohlich and Spencer~\cite{fs1981}, with recent structural refinements establishing a sharp single threshold on \(\Z^2\)~\cite{vel2023}. For quantum lattice systems at positive temperature, however, proving a BKT transition has remained a longstanding open problem~\cite{frohlich2024}. Low-temperature long-range order is known in dimensions \(d \ge 3\)~\cite{dls1978} and in the ground state in \(d \ge 2\) for all spins~\cite{kls1988}, yet at positive temperature in two dimensions the known power-law upper bounds~\cite{komaTasaki1992,fu2015,bfu2017} are compatible with exponential decay at every temperature. Very recently, Heeney, Lis, Ryan, and Ueltschi~\cite{hlru2026} established quantum Simon--Lieb and Messager--Miracle-Sol\'e inequalities yielding an exponential-versus-inverse-linear dichotomy for subsequential limits and openness of the exponential regime in two dimensions, while leaving open fixed-temperature algebraic existence, all-period convergence, the twist-mass identity, and stiffness separation.

Recently, a companion work~\cite{misaki2026bkt} established positive-temperature BKT transitions at fixed microscopic interactions for the two-dimensional quantum XY model at large spin \(S \ge 196\) and for the untruncated soft-core Bose--Hubbard model at large well center \(\nu \ge 2^{15456}\), together with an all-spin fixed-temperature dichotomy valid down to \(S = 1/2\). Those low-temperature proofs relied fundamentally on semiclassical large-amplitude structure: either many spin levels per site (\(S \ge 196\)) or a deep local occupation well (\(\nu \ge 2^{15456}\)) kept the on-site phase well defined across short imaginary-time slabs. At the opposite extreme, namely the spin-\(1/2\) quantum XY ferromagnet,
\begin{equation}\label{eq:intro-H}
  H
  = -J \sum_{\langle x, y \rangle} \bigl(S_x^x S_y^x + S_x^y S_y^y\bigr)
  = -\frac{J}{2} \sum_{\langle x, y \rangle} \bigl(S_x^+ S_y^- + S_x^- S_y^+\bigr),
  \qquad J > 0,
\end{equation}
each site has only a two-dimensional Hilbert space (equivalently, hard-core bosons at mean half filling~\cite{mm1956}). There is no controlled large-spin parameter, quantum zero-point fluctuations are maximal, and yet~\eqref{eq:intro-H} is the canonical benchmark for quantum BKT physics studied in Monte Carlo simulations~\cite{loh1985,ding1990,harada1997,harada1998,ceccarelli2013}, directly realized in optical-lattice hard-core boson experiments~\cite{fitzner2026}, and modeled experimentally by quasi-two-dimensional easy-plane spin-\(1/2\) ferromagnets such as \(\mathrm{K}_2\mathrm{CuF}_4\)~\cite{hirakawa1982} alongside BKT studies in superfluid \({}^4\mathrm{He}\) films and ultracold Bose gases~\cite{bishop1978,hadzibabic2006,bloch2008}.

Equally fundamental is a subtle distinction between two definitions of superfluid stiffness in two dimensions~\cite{swz1993,ps2000,melko2004}. On a periodic square torus \(\Lambda_N = (\Z/N\Z)^2\), one may either twist the boundary condition uniformly by a total angle \(\theta\) across a single seam and measure the curvature \(U_N = \beta\Upsilon_N = -\partial_\theta^2 \log Z_N(\theta)\vert_{\theta = 0}\), or apply a static transverse Peierls field modulated at wave number \(q \in (0, \pi)\), take the thermodynamic limit \(N \to \infty\) first at fixed \(q\) (along allowed lattice momenta \(q_N \to q\)) to obtain \(F_\infty(q)\), and then send \(q \downarrow 0\) to define the ordered transverse stiffness \(T(b) = \beta\Upsilon_{\mathrm{tr}} = \lim_{q \downarrow 0} F_\infty(q)\)~\cite{swz1993}. In a disordered phase with exponential clustering (and heuristically in ordered superfluids in \(d \ge 3\)), the two limits commute. In a two-dimensional BKT superfluid, by contrast, global winding fluctuations on a finite torus are expected to depress the uniform twist curvature \(U_N\) strictly below the bulk phase rigidity~\cite{ps2000,melko2004}. Establishing a strict separation between the two static limits \(U_N\) and \(T(b)\) directly from the microscopic lattice Hamiltonian, without invoking a continuum effective action or dynamical response assumptions, is the second core result of this paper.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.60,5.85);

  \fill[hotfill] (1.10,0.95) rectangle (2.85,5.85);

  \fill[coldfill] (6.20,0.95) rectangle (8.60,5.85);

  \draw[hotink,line width=0.95pt] (2.85,0.95) -- (2.85,5.85);
  \draw[coldink,line width=0.95pt] (6.20,0.95) -- (6.20,5.85);

  \draw[midgray,densely dotted,line width=0.75pt] (3.95,0.95) -- (3.95,2.30);
  \draw[midgray,densely dotted,line width=0.75pt] (5.15,0.95) -- (5.15,2.90);

  \draw[coldink!75,densely dashed,line width=0.75pt] (6.20,1.62) -- (8.60,1.62);

  \draw[coldink,line width=1.45pt] (1.10,0.98) -- (3.95,0.98);
  \draw[coldink,line width=1.45pt] (6.20,3.62) .. controls (7.05,4.08) and (7.85,4.62) .. (8.60,5.20);
  \draw[coldink,densely dashed,line width=0.95pt] (5.15,2.90) .. controls (5.60,3.24) and (5.90,3.45) .. (6.20,3.62);

  \draw[accentred,dash dot,line width=1.2pt] (6.20,2.45) .. controls (7.05,2.82) and (7.85,3.28) .. (8.60,3.82);
  \draw[accentred,dotted,line width=0.95pt] (5.15,1.94) .. controls (5.60,2.16) and (5.90,2.31) .. (6.20,2.45);

  \draw[accentred,<->,line width=0.85pt] (7.50,3.10) -- (7.50,4.35);
  \node[anchor=west,font=\scriptsize,text=accentred,align=left] at (7.58,4.06)
    {Gap\\[-1pt]\(\epsilon_b > 0\)};

  \fill[hotink] (2.85,0.98) circle (2.0pt);
  \draw[coldink,fill=white,line width=0.85pt] (3.95,0.98) circle (2.0pt);
  \fill[coldink] (3.95,2.30) circle (2.0pt);
  \fill[coldink] (5.15,2.90) circle (2.0pt);
  \draw[accentred,fill=white,line width=0.85pt] (5.15,1.94) circle (2.0pt);
  \fill[coldink] (6.20,3.62) circle (2.0pt);
  \draw[accentred,fill=white,line width=0.85pt] (6.20,2.45) circle (2.0pt);

  \node[anchor=north,font=\fontsize{6.8pt}{8.0pt}\selectfont\bfseries,text=hotink,align=center] at (1.98,5.30)
    {Exponential\\[-1pt]\(\mu(b) > 0\)};
  \node[anchor=north,font=\fontsize{6.6pt}{8.0pt}\selectfont,text=hotink,align=center] at (1.98,4.48)
    {\(U_N \to 0\)\\[-1pt]\(T(b) = 0\)};

  \node[anchor=north,font=\fontsize{6.8pt}{8.0pt}\selectfont\bfseries,text=coldink,align=center] at (7.40,5.72)
    {Algebraic BKT\\[-1pt]\(\mu(b) = 0\)};

  \node[anchor=north,font=\fontsize{6.6pt}{7.8pt}\selectfont,text=subgray,align=center] at (4.55,3.72)
    {Endpoints\\[-1pt]\(u \le v\)};

  \node[anchor=south east,font=\fontsize{6.5pt}{7.5pt}\selectfont,text=coldink] at (8.48,1.66) {\(U_N > 91/1000\)};

  \draw[coldink,line width=1.45pt] (3.12,5.36) -- (3.58,5.36);
  \fill[coldink] (3.35,5.36) circle (1.6pt);
  \node[anchor=west,font=\scriptsize] at (3.65,5.36) {\(T(b) = \beta\Upsilon_{\mathrm{tr}}\)};

  \draw[accentred,dash dot,line width=1.2pt] (3.12,4.88) -- (3.58,4.88);
  \draw[accentred,fill=white,line width=0.8pt] (3.35,4.88) circle (1.6pt);
  \node[anchor=west,font=\scriptsize] at (3.65,4.88) {\(\limsup_{N\text{ even}} U_N\)};

  \draw[coldink!75,densely dashed,line width=0.75pt] (3.12,4.40) -- (3.58,4.40);
  \node[anchor=west,font=\scriptsize] at (3.65,4.40) {Uniform floor};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.20,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.60,5.85);

\foreach \tx in {1.10, 2.85, 3.95, 5.15, 6.20, 8.60} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.85) -- (\tx,5.72);
}
\foreach \tx in {1.98, 3.40, 4.55, 5.68, 7.40} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.85) -- (\tx,5.78);
}
\node[below=2pt,font=\scriptsize] at (1.10,0.95) {\(0\)};
\node[below=2pt,font=\scriptsize,text=hotink] at (2.85,0.95) {\(\frac{897}{2500}\)};
\node[below=2pt,font=\scriptsize,text=subgray] at (3.95,0.95) {\(u\)};
\node[below=2pt,font=\scriptsize,text=subgray] at (5.15,0.95) {\(v\)};
\node[below=2pt,font=\scriptsize,text=coldink] at (6.20,0.95) {\(2^{3502}\)};
\node[font=\footnotesize] at (4.85,0.18) {Inverse temperature \(b = \beta J\) (not to scale)};

\foreach \ty in {0.95, 1.62, 2.95, 4.25, 5.55} {
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.60,\ty) -- (8.47,\ty);
}
\foreach \ty in {2.28, 3.60, 4.90} {
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.45pt] (8.60,\ty) -- (8.53,\ty);
}
\node[left=2pt,font=\scriptsize] at (1.10,0.95) {\(0\)};
\node[rotate=90,font=\footnotesize] at (0.46,3.40) {Dimensionless stiffness};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.92,5.86) {(b)};

\begin{scope}[shift={(9.95,3.34)}]
  \foreach \ix in {0,1,2,3,4} {
    \draw[subgray!45,line width=0.5pt] (\ix*0.76,0) -- (\ix*0.76,1.50);
  }
  \foreach \iy in {0,1,2,3} {
    \draw[subgray!45,line width=0.5pt] (0,\iy*0.50) -- (3.04,\iy*0.50);
  }
  \fill[hotfill!80] (-0.10,1.00) rectangle (3.14,1.50);
  \foreach \ix in {0,1,2,3,4} {
    \draw[accentred,line width=1.15pt,->] (\ix*0.76,1.00) -- (\ix*0.76,1.47);
  }
  \draw[accentred,densely dashed,line width=0.75pt] (-0.15,1.25) -- (3.19,1.25);
  \foreach \ix in {0,1,2,3,4} {
    \foreach \iy in {0,1,2,3} {
      \fill[black] (\ix*0.76,\iy*0.50) circle (1.2pt);
    }
  }
  \node[anchor=west,font=\scriptsize,text=accentred] at (3.26,1.25) {\(\ee^{\pm\ii\theta}\)};
  \node[anchor=south,font=\scriptsize\bfseries,text=subgray] at (1.52,1.58)
    {Uniform seam twist \(U_N = F_N(0)\)};
\end{scope}

\begin{scope}[shift={(9.95,0.95)}]
  \fill[coldfill!55] (-0.10,0) rectangle (3.14,1.59);
  \foreach \ix in {0,1,2,3,4} {
    \draw[subgray!45,line width=0.5pt] (\ix*0.76,0) -- (\ix*0.76,1.59);
  }
  \foreach \iy in {0,1,2,3} {
    \draw[subgray!45,line width=0.5pt] (0,\iy*0.53) -- (3.04,\iy*0.53);
  }
  \foreach \ix/\sgn/\col in {0/1/coldink, 1/0.45/coldink, 2/-1/accentred, 3/-0.45/accentred, 4/1/coldink} {
    \foreach \iy in {0,1,2} {
      \pgfmathsetmacro{\ya}{\iy*0.53+0.07}
      \pgfmathsetmacro{\yb}{\iy*0.53+0.46}
      \ifdim \sgn pt > 0pt
        \draw[\col,line width=1.05pt,->] (\ix*0.76,\ya) -- (\ix*0.76,\yb);
      \else
        \draw[\col,line width=1.05pt,->] (\ix*0.76,\yb) -- (\ix*0.76,\ya);
      \fi
    }
  }
  \foreach \ix in {0,1,2,3,4} {
    \foreach \iy in {0,1,2,3} {
      \fill[black] (\ix*0.76,\iy*0.53) circle (1.2pt);
    }
  }
  \draw[coldink,line width=0.85pt,domain=0:3.04,samples=40]
    plot (\x,{1.84 + 0.15*cos(deg(2*pi*\x/3.04))});
  \node[anchor=west,font=\scriptsize,text=coldink] at (3.24,1.84) {\(\cos(qx)\)};
  \node[anchor=west,font=\scriptsize,text=subgray] at (3.24,0.80) {\(F_N(q)\)};
  \node[anchor=north,font=\scriptsize\bfseries,text=coldink] at (1.52,-0.12)
    {\(\mu(b) = 0\): \(T(b) > \limsup_{N\text{ even}} U_N\)};
\end{scope}
\end{tikzpicture}
\caption{Overview of the certified phase structure and stiffness separation in the two-dimensional spin-\(1/2\) quantum XY model. (a) Phase map along the dimensionless inverse temperature \(b = \beta J\) (both the horizontal scale and the rising curves are schematic; temperature monotonicity is not proved). The red region \(0 < b \le 897/2500\) lies in the exponential phase (\(\mu(b) > 0\)), where correlations decay exponentially and both \(U_N \to 0\) and \(T(b) = 0\). The blue ray \(b \ge 2^{3502}\) lies in the algebraic BKT phase (\(\mu(b) = 0\)), where \(U_N > 91/1000\) at all periods, \(\liminf_{N\text{ even}} U_N/b \ge c_0\), \(\liminf_N U_N \ge (\log b)/5\), and the ordered transverse stiffness \(T(b) = \beta\Upsilon_{\mathrm{tr}}\) strictly exceeds \(\limsup_{N\text{ even}} U_N\). The white window together with its upper endpoint \(2^{3502}\) contains finite transition endpoints \(897/2500 < u \le v \le 2^{3502}\) with \((0, u)\) exponential and both \(u\) and \([v, \infty)\) algebraic (so \(T(u) > 0\) and \(T(v) > 0\)); uniqueness \(u = v\) remains open. (b) Physical contrast between the two static probes on \(\Lambda_N\): a uniform twist \(\theta\) across one periodic seam yields \(U_N = F_N(0)\), whereas transversely modulated vertical-bond fields \(\cos(qx)/N\) and \(\sin(qx)/N\) yield \(F_N(q)\), whose ordered limit \(T(b) = \lim_{q\downarrow 0}\lim_{N\to\infty} F_N(q_N)\) (along allowed lattice momenta \(q_N \to q \in (0, \pi)\) with \(N q_N \in 2\pi\Z\)) strictly exceeds \(\limsup_{N\text{ even}} U_N\) throughout \(\mu(b) = 0\).}
\label{fig:overview}
\end{figure}

\subsection{Summary of main results}\label{subsec:intro-summary}

Working exclusively in the microscopic spin-\(1/2\) model~\eqref{eq:intro-H} on periodic square tori \(\Lambda_N = (\Z/N\Z)^2\) of all integer side lengths \(N \ge 4\) at fixed \(b = \beta J > 0\), we prove four main families of results (summarized in Figure~\ref{fig:overview} and stated precisely in Section~\ref{sec:model}):
\begin{enumerate}
  \item \emph{Full-plane convergence and sharpened dichotomy (Section~\ref{sec:plane}).} At every fixed \(b > 0\), the equal-time two-point function \(G_N(z) = \langle S_0^+ S_z^-\rangle\) converges across \emph{all} integer periods \(N \ge 4\) (odd and even alike) to a strictly positive full-plane limit \(G(z) > 0\) obeying \(G_N(x) \le (1 + D_N(x))^{-\eta_b}\) and \(G(z) \le (1 + D(z))^{-\eta_b}\) with \(\eta_b = [128(1 + b/2)]^{-1}\), so the condensate density vanishes (\(N^{-2}\sum_x G_N(x) \to 0\)). The plane axial inverse correlation length \(\lim_{k\to\infty}(-k^{-1}\log G(k,0))\) equals the even-period quarter-twist mass \(\mu(b) \ge 0\). Every \(b > 0\) obeys a sharp dichotomy: either \(\mu(b) > 0\), where \(G_N\), \(G\), and \(U_N\) decay exponentially at every rate \(0 < r < \mu(b)\), or \(\mu(b) = 0\), where \(G_N\) and \(G\) satisfy an inverse-linear lower bound \(c_b/(1 + D_N)\) and \(c_b/(1 + D)\) across all lattice directions, \(U_N > 91/1000\) at every integer period \(N \ge 4\), and \(U_N \ge d_N > 897/5000 > \alpha\) at every even period. Every \(0 < b \le 897/2500\) lies in the exponential phase.
  \item \emph{Fixed-temperature spin-\(1/2\) BKT phase and finite endpoints (Section~\ref{sec:lowtemp}).} For every fixed \(b \ge 2^{3502}\), the model lies in the algebraic phase \(\mu(b) = 0\). Because the positive-mass set is open in \(b\), there exist finite positive transition endpoints \(897/2500 < u \le v \le 2^{3502}\) such that \((0, u)\) is exponential, \(u\) and \([v, \infty)\) are algebraic, and positive-mass points approach \(v\) from the left, without any assumption of monotonicity in temperature.
  \item \emph{Quantitative low-temperature stiffness bounds (Section~\ref{sec:lowtemp}).} For every fixed \(b \ge 2^{3502}\), setting \(c_0 = 1/(8 \times 10^{175}) \ge 2^{-620}\), the even-period helicity modulus and ordered transverse stiffness satisfy \(\liminf_{N\text{ even}} (\Upsilon_N/J) \ge c_0\) and \(\Upsilon_{\mathrm{tr}}/J > c_0\), while the dimensionless curvature obeys the all-period bound \(\liminf_{N \to \infty} U_N \ge (\log b)/5\) (covering odd and even periods alike) and the quarter-twist ratio decays as \(Z_N(\pi/2)/Z_N(0) \le \ee^{-2 c_0 b}\) for all sufficiently large even \(N\).
  \item \emph{Ordered transverse response and strict stiffness separation (Section~\ref{sec:stiffness}).} For every \(b > 0\) and every interior wave number \(q \in (0, \pi)\), \(F_{N_j}(q_j)\) converges along arbitrary sequences \(N_j \to \infty\) and eventually allowed lattice momenta \(q_j \to q\) (\(N_j q_j \in 2\pi\Z\)) to a common monotone limit \(F_\infty(q)\), whose right limit \(T(b) = \lim_{q\downarrow 0} F_\infty(q) \in [0, b/2]\) exists. Throughout the entire zero-mass phase \(\mu(b) = 0\), \(T(b)\) strictly exceeds \(\limsup_{N\text{ even}} U_N\), with a strictly positive finite-volume gap \(\liminf_{N\text{ even}}[F_N(2\pi/N) - U_N] > 0\) already at the fundamental mode. Conversely, throughout the entire massive phase \(\mu(b) > 0\), \(\abs{F_N(q) - U_N} \le C_b q^2\) uniformly in \(N \ge 4\) and allowed \(q\), forcing every eventually allowed joint limit with \(q_j \to 0\) to vanish and characterizing the phase boundary by \(T(b) > 0 \iff \mu(b) = 0\).
\end{enumerate}

All twelve public theorems underlying these results have been formally proved from first principles in Lean~4.36.0 and its mathematical library~\cite{lean4,mathlib} with no unverified axioms, no numerical floating-point approximations, and no externally assumed statistical-mechanics results; the standalone Apache-2.0 formalization is publicly available at \url{https://github.com/takkyu2/spin-half-bkt-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667897}, and Appendix~\ref{app:verification} collects a complete theorem concordance and a guide to the principal proof modules. Section~\ref{sec:discussion} discusses the physical mechanism behind stiffness separation, experimental probes, and open problems.

\section{Microscopic Model and Main Theorems}\label{sec:model}

\subsection{Hamiltonian and hard-core boson representation}\label{subsec:model-ham}

For each integer \(n \in \Nat\), let \(N := n + 4 \ge 4\) and define the two-dimensional square torus \(\Lambda_N := (\Z/N\Z)^2\). Each site \(x = (x_1, x_2) \in \Lambda_N\) has periodic coordinate distances
\begin{align}\label{eq:model-dists}
  \rad(z) &:= \min(z, N - z) \qquad (z \in \{0, \dots, N - 1\}), \nonumber\\
  D_N(x) &:= \rad(x_1) + \rad(x_2),
  \qquad
  R_N(x) := \max\bigl(\rad(x_1), \rad(x_2)\bigr).
\end{align}
On the infinite integer lattice \(\Z^2\), we write \(D(z) := \abs{z_1} + \abs{z_2}\) and \(R(z) := \max(\abs{z_1}, \abs{z_2})\) for \(z = (z_1, z_2) \in \Z^2\), and denote by \(z \bmod N \in \Lambda_N\) the canonical reduction modulo \(N\). Let \(E_N\) be the set of \(2 N^2\) positively oriented nearest-neighbor bonds \(e = (x, i)\), where \(x \in \Lambda_N\) and \(i \in \{1, 2\}\) selects the unit lattice shift \(e_1 = (1, 0)\) or \(e_2 = (0, 1)\), so that the terminal endpoint is \(x + e_i\). Since \(N \ge 4\), the underlying graph is simple: every bond joins two distinct sites, distinct bonds have distinct unordered endpoint pairs, and no bond is the reverse of another positively oriented bond.

Let \(\Omega_N := \{0, 1\}^{\Lambda_N}\) be the computational basis of local occupations, so \(\abs{\Omega_N} = 2^{N^2}\). For each site \(x \in \Lambda_N\), define the real matrix \(S_x^+\) on \(\R^{\Omega_N}\) by
\begin{equation}\label{eq:model-ladder}
  (S_x^+)_{\sigma, \tau}
  := \begin{cases}
       1 & \text{if } \sigma(x) = \tau(x) + 1 \text{ and } \sigma(y) = \tau(y) \text{ for all } y \ne x,\\
       0 & \text{otherwise},
     \end{cases}
\end{equation}
together with \(S_x^- := (S_x^+)^\top\) and the diagonal occupation matrix \(n_x := \mathrm{diag}(\sigma(x))\). Over \(\C\), set the physical spin-\(1/2\) operators
\begin{equation}\label{eq:model-spins}
  S_x^x := \frac{1}{2}(S_x^+ + S_x^-),
  \qquad
  S_x^y := -\frac{\ii}{2}(S_x^+ - S_x^-).
\end{equation}
Each positively oriented bond \(e = (x, i) \in E_N\) carries two directed arcs: forward (\(x \to x + e_i\)) and reverse (\(x + e_i \to x\)). For an arc \(a\) with source \(\mathrm{src}(a)\) and destination \(\mathrm{dst}(a)\), the directed hop operator is \(h_a := S_{\mathrm{dst}(a)}^+ S_{\mathrm{src}(a)}^-\). For coupling \(J > 0\), the ferromagnetic spin-\(1/2\) quantum XY Hamiltonian on \(\Lambda_N\) is
\begin{equation}\label{eq:model-H}
  H_N(J)
  := -J \sum_{e = (x, i) \in E_N} \bigl(S_{x + e_i}^x S_x^x + S_{x + e_i}^y S_x^y\bigr)
  = -\frac{J}{2} \sum_{a} h_a,
\end{equation}
where the second sum runs over all \(4 N^2\) directed nearest-neighbor arcs. Throughout, all thermal traces are taken over the full \(2^{N^2}\)-dimensional Hilbert space \(\C^{\Omega_N}\) with no restriction on total magnetization or particle number:
\begin{equation}\label{eq:model-ZG}
  Z_N(J, \beta) := \Tr\bigl(\ee^{-\beta H_N(J)}\bigr),
  \qquad
  G_N(J, \beta; x) := \frac{\Tr\bigl(\ee^{-\beta H_N(J)} S_0^+ S_x^-\bigr)}{Z_N(J, \beta)}.
\end{equation}
Because \(\beta H_N(J)\) depends only on the dimensionless inverse temperature \(b := \beta J > 0\), we write \(Z_N(0) := Z_N(1, b)\) (with directed-hop weight \(c := b/2\) in \(-\beta H_N(J) = c \sum_a h_a\), and Pauli bond weight \(\rho := b/4\) in the \(\pm 1\)-eigenvalue Pauli basis) and \(G_N(x) := G_N(1, b; x)\) when \(b > 0\) is fixed.

\subsection{Seam twists and static transverse response}\label{subsec:model-twists}

Fix a coordinate axis \(i \in \{1, 2\}\) and a real twist angle \(\theta \in \R\). For a directed arc \(a\), define the seam-crossing indicator \(\chi_i(a) \in \{-1, 0, +1\}\) to equal \(+1\) if \(a\) is the forward arc of a bond \(e = (x, i)\) with \(x_i = N - 1\), \(-1\) if \(a\) is the reverse arc of such a bond, and \(0\) otherwise. The seam-twisted Hamiltonian and partition function are
\begin{equation}\label{eq:model-seam}
  H_N^{(i)}(J, \theta) := -\frac{J}{2} \sum_a \ee^{\ii \theta \chi_i(a)} h_a,
  \qquad
  Z_N^{(i)}(\theta) := \operatorname{Re}\Tr\bigl(\ee^{-\beta H_N^{(i)}(J, \theta)}\bigr).
\end{equation}
(Proposition~\ref{prop:micro-thermal} below shows that \(H_N^{(i)}(J, \theta)\) is Hermitian and the trace itself is strictly positive and real.) The quarter-twist partition deficit and dimensionless helicity modulus are
\begin{equation}\label{eq:model-dU}
  d_N^{(i)} := 1 - \frac{Z_N^{(i)}(\pi/2)}{Z_N(0)},
  \qquad
  U_N^{(i)} := -\left.\frac{\partial^2}{\partial \theta^2} \log Z_N^{(i)}(\theta)\right\vert_{\theta = 0}
  = \beta \Upsilon_N^{(i)},
\end{equation}
so that \(\Upsilon_N^{(i)} / J = U_N^{(i)} / b\). By lattice rotation symmetry, \(d_N^{(i)}\) and \(U_N^{(i)}\) are independent of the axis \(i\).

To probe spatially modulated static currents, let \(f : E_N \to \R\) be any real field on positively oriented bonds and define the Peierls-deformed generator (corresponding to \(-\beta H(t f)\)) and partition function
\begin{equation}\label{eq:model-peierls}
  \mathcal{A}_N(b, f, t) := \frac{b}{2} \sum_{e \in E_N} \Bigl(\ee^{\ii t f(e)} h_{(e, +)} + \ee^{-\ii t f(e)} h_{(e, -)}\Bigr),
  \qquad
  Z_N(b, f, t) := \operatorname{Re}\Tr\bigl(\ee^{\mathcal{A}_N(b, f, t)}\bigr),
\end{equation}
where \((e, +)\) and \((e, -)\) denote the forward and reverse arcs on bond \(e\), and define the Peierls curvature
\begin{equation}\label{eq:model-K}
  K_N(b, f) := -\left.\frac{\partial^2}{\partial t^2} \log Z_N(b, f, t)\right\vert_{t = 0}.
\end{equation}
For any real wave number \(q \in \R\), define two fields supported exclusively on vertical bonds \(e = ((x_1, x_2), 2) \in E_N\) (with canonical coordinate representative \(x_1 \in \{0, \dots, N - 1\}\)) by
\begin{equation}\label{eq:model-vfields}
  f_{q, c}(e) := \frac{\cos(q x_1)}{N},
  \qquad
  f_{q, s}(e) := \frac{\sin(q x_1)}{N},
\end{equation}
and zero on horizontal bonds. The static transverse response at wave number \(q\) is the sum of the two curvatures,
\begin{equation}\label{eq:model-F}
  F_N(b, q) := K_N(b, f_{q, c}) + K_N(b, f_{q, s}).
\end{equation}
The factor \(1/N\) normalizes the total integrated phase across the vertical direction so that \(F_N(b, 0) = U_N^{(i)}\) agrees exactly with the uniform seam-twist stiffness. A wave number \(q \in \R\) is called \emph{allowed} on \(\Lambda_N\) if \(N q \in 2\pi \Z\); the fundamental nonzero allowed wave number is \(q_1(N) := 2\pi / N\). For each \(q \in (0, \pi)\), write \(q_N^* := \lfloor q / q_1(N) \rfloor\, q_1(N)\) for the nearest allowed wave number at or below \(q\), and define (whenever the limits exist, as proved in Theorem~\ref{thm:stiffness})
\begin{equation}\label{eq:model-limits}
  F_\infty(b, q) := \lim_{N \to \infty} F_N(b, q_N^*),
  \qquad
  T(b) := \lim_{q \downarrow 0} F_\infty(b, q) = \beta \Upsilon_{\mathrm{tr}}(b).
\end{equation}

Finally, let \(\alpha \in (7/40, 9/50)\) denote the unique root in that interval of the quartic threshold equation
\begin{equation}\label{eq:model-alpha}
  \bigl[2(1 - \alpha)^2 - 1\bigr]^2 = \alpha(1 - \alpha)^2,
\end{equation}
and define the even-period twist mass at fixed \(b > 0\) by
\begin{equation}\label{eq:model-mass}
  \mu(b) := \sup_{k \in \Nat} \frac{1}{2k + 4} \log\frac{\alpha}{d_{2k + 4}^{(1)}}.
\end{equation}

\subsection{Statements of the main theorems}\label{subsec:model-theorems}

We begin with the microscopic operator identities and finite-volume thermal regularity of all twist and Peierls observables.

\begin{proposition}[Microscopic equivalence and Peierls regularity]\label{prop:micro-thermal}
\leavevmode
\begin{enumerate}
  \item \emph{Hard-core spin-\(1/2\) structure.} For every integer \(N \ge 4\) and every site \(x \in \Lambda_N\), the operators~\eqref{eq:model-ladder} satisfy \((S_x^+)^2 = 0\), \(S_x^+ S_x^- = n_x\), \(S_x^- S_x^+ + n_x = \mathbf{1}\), and \([S_x^-, S_y^+] = 0\) for \(x \ne y\). For every \(J > 0\) and \(\beta > 0\), the Hamiltonian \(H_N(J)\) in~\eqref{eq:model-H} is nonzero and equals both the spin-\(1/2\) XY sum and the directed hard-core hopping sum; in the full \(2^{N^2}\)-state Gibbs trace, the mean occupation satisfies
  \begin{equation}\label{eq:half-filling}
    \frac{\Tr(\ee^{-\beta H_N(J)} n_x)}{Z_N(J, \beta)} = \frac{1}{2}
    \qquad \text{for every } x \in \Lambda_N,
  \end{equation}
  and \(G_N(J, \beta; x)\), \(Z_N^{(i)}(\theta)\), and \(U_N^{(i)}\) depend on \((J, \beta)\) solely through \(b = \beta J\).
  \item \emph{Thermal positivity and curvature bounds.} For every fixed \(b > 0\) and every integer \(N \ge 4\): \(Z_N(0) > 0\); for each axis \(i \in \{1, 2\}\) and every \(\theta \in \R\), \(H_N^{(i)}(J, \theta)\) is Hermitian and \(\Tr(\ee^{-\beta H_N^{(i)}(J, \theta)}) = Z_N^{(i)}(\theta) > 0\) is real, with \(Z_N^{(i)}(0) = Z_N(0)\); \(\theta \mapsto \log Z_N^{(i)}(\theta)\) is twice differentiable at \(\theta = 0\) with first derivative \(0\) and second derivative \(-U_N^{(i)}\); and
  \begin{equation}\label{eq:thermal-bounds}
    0 < d_N^{(i)} < 1,
    \qquad
    d_N^{(i)} \le U_N^{(i)} \le \frac{b}{2}.
  \end{equation}
  Likewise, for every real bond field \(f : E_N \to \R\) and every \(t \in \R\), \(\mathcal{A}_N(b, f, t)\) is Hermitian, \(\Tr(\ee^{\mathcal{A}_N(b, f, t)}) = Z_N(b, f, t) > 0\) is real with \(Z_N(b, f, 0) = Z_N(0)\), and \(t \mapsto \log Z_N(b, f, t)\) has first derivative \(0\) and second derivative \(-K_N(b, f)\) at \(t = 0\). Moreover,
  \begin{equation}\label{eq:F-basic}
    F_N(b, 0) = U_N^{(i)} \quad (i \in \{1, 2\}),
    \qquad
    0 \le F_N(b, q) \le \frac{b}{2} \quad \text{for all } q \in \R.
  \end{equation}
\end{enumerate}
\end{proposition}

Our next theorem establishes the all-period full-plane thermodynamic limit, the all-temperature power-law upper bound, absence of condensation, and exact identification of the axial inverse correlation length with the finite-box twist mass \(\mu(b)\).

\begin{theorem}[Full-plane limit and twist-mass criterion]\label{thm:plane-mass}
There is a unique real root \(\alpha \in (7/40, 9/50)\) of~\eqref{eq:model-alpha}, and the positive-mass set \(\{b > 0 : \mu(b) > 0\}\) is open in \(\R\). Fix any \(b > 0\) and set \(\eta_b := [128(1 + b/2)]^{-1} > 0\).
\begin{enumerate}
  \item \emph{All-period plane limit and power-law upper bound.} For every \(z \in \Z^2\), the full-plane correlation
  \begin{equation}\label{eq:plane-lim}
    G(z) := \lim_{N \to \infty} G_N(z \bmod N)
  \end{equation}
  exists as \(N \to \infty\) along all integer periods \(N \ge 4\). Both finite-volume and plane two-point functions satisfy
  \begin{equation}\label{eq:power-upper}
    0 < G_N(x) \le \bigl(1 + D_N(x)\bigr)^{-\eta_b} \quad (x \in \Lambda_N),
    \qquad
    0 < G(z) \le \bigl(1 + D(z)\bigr)^{-\eta_b} \quad (z \in \Z^2),
  \end{equation}
  and the condensate density vanishes: \(\lim_{N \to \infty} N^{-2} \sum_{x \in \Lambda_N} G_N(x) = 0\).
  \item \emph{Mass criterion and axial correlation length.} The supremum~\eqref{eq:model-mass} is finite, nonnegative, and independent of the seam axis \(i \in \{1, 2\}\). It satisfies
  \begin{equation}\label{eq:mass-identities}
    \mu(b)
    = \lim_{k \to \infty} \frac{-\log G(k, 0)}{k}
    = \lim_{k \to \infty} \frac{-\log d_{2k + 4}^{(i)}}{2k + 4}
    = \lim_{k \to \infty} \frac{-\log U_{2k + 4}^{(i)}}{2k + 4}.
  \end{equation}
  Moreover, for every \(r \in \R\) and each axis \(i \in \{1, 2\}\), one has \(r < \mu(b)\) if and only if \(d_{2k + 4}^{(i)} < \alpha \ee^{-r(2k + 4)}\) for some \(k \in \Nat\); in particular, \(\mu(b) = 0\) if and only if \(d_{2k + 4}^{(i)} \ge \alpha\) for every \(k \in \Nat\).
\end{enumerate}
\end{theorem}

The twist mass \(\mu(b)\) partitions the entire positive temperature axis into two mutually exclusive, exhaustive phases with uniform quantitative consequences across all integer periods.

\begin{theorem}[Sharp phase dichotomy and high-temperature regime]\label{thm:dichotomy}
Fix any \(b > 0\). Exactly one of the following two alternatives holds:
\begin{enumerate}
  \item \emph{Exponential phase (\(\mu(b) > 0\)).} One has \(\lim_{N \to \infty} U_N^{(i)} = 0\) for both axes \(i\), and for every \(0 < r < \mu(b)\) there exists a constant \(C_{b, r} > 0\) such that for all \(z \in \Z^2\), all integer periods \(N \ge 4\), all \(x \in \Lambda_N\), and both axes \(i \in \{1, 2\}\),
  \begin{equation}\label{eq:short-bounds}
    G(z) \le C_{b, r} \ee^{-r R(z)},
    \qquad
    G_N(x) \le C_{b, r} \ee^{-r R_N(x)},
    \qquad
    U_N^{(i)} \le C_{b, r} N^2 \ee^{-r N}.
  \end{equation}
  \item \emph{Algebraic phase (\(\mu(b) = 0\)).} There exists a constant \(c_b > 0\) such that for all integer periods \(N \ge 4\), all \(x \in \Lambda_N\), and all \(z \in \Z^2\),
  \begin{equation}\label{eq:alg-lower}
    G_N(x) \ge \frac{c_b}{1 + D_N(x)},
    \qquad
    G(z) \ge \frac{c_b}{1 + D(z)},
  \end{equation}
  together with~\eqref{eq:power-upper} and uniform stiffness lower bounds for both axes \(i \in \{1, 2\}\):
  \begin{equation}\label{eq:alg-stiff}
    \frac{7}{40} < \alpha < \frac{897}{5000} < d_{2k + 4}^{(i)} \le U_{2k + 4}^{(i)} \quad (k \in \Nat),
    \qquad
    U_N^{(i)} > \frac{91}{1000} > \frac{2}{25} \quad (N \ge 4).
  \end{equation}
\end{enumerate}
Furthermore, every \(b \in (0, 897/2500]\) lies in the exponential phase (\(\mu(b) > 0\)).
\end{theorem}

Next, we prove that the spin-\(1/2\) model enters the algebraic BKT phase on an unbounded fixed-temperature low-temperature ray, with quantitative stiffness bounds and finite transition endpoints.

\begin{theorem}[Fixed-temperature spin-\(1/2\) BKT phase and transition endpoints]\label{thm:low-bkt}
\leavevmode
\begin{enumerate}
  \item \emph{Low-temperature algebraic ray.} Every fixed \(b \ge 2^{3502}\) lies in the algebraic phase (\(\mu(b) = 0\)), and therefore satisfies all bounds of Theorem~\ref{thm:dichotomy}(2).
  \item \emph{Quantitative low-temperature stiffness.} Set \(c_0 := 1/(8 \times 10^{175})\), so that \(c_0 \ge 2^{-620} > 0\). For every fixed \(b \ge 2^{3502}\) and both axes \(i \in \{1, 2\}\),
  \begin{equation}\label{eq:quant-stiff}
    \liminf_{k \to \infty} \frac{\Upsilon_{2k + 4}^{(i)}}{J} \ge c_0,
    \qquad
    \frac{\Upsilon_{\mathrm{tr}}(b)}{J} > c_0,
    \qquad
    \liminf_{N \to \infty} U_N^{(i)} \ge \frac{\log b}{5} > 0,
  \end{equation}
  where the third lower limit includes all odd and even integer periods \(N \ge 4\). Moreover, for all sufficiently large \(k \in \Nat\),
  \begin{equation}\label{eq:quant-quarter}
    \frac{Z_{2k + 4}^{(i)}(\pi/2)}{Z_{2k + 4}(0)} \le \ee^{-2 c_0 b}.
  \end{equation}
  \item \emph{Finite transition endpoints.} There exist finite positive inverse temperatures \(u, v \in \R\) satisfying
  \begin{equation}\label{eq:endpoints}
    \frac{897}{2500} < u \le v \le 2^{3502}
  \end{equation}
  such that every \(b \in (0, u)\) lies in the exponential phase, \(u\) and every \(b \ge v\) lie in the algebraic phase, and for every \(s < v\) there exists \(b \in (s, v) \cap (0, \infty)\) lying in the exponential phase.
\end{enumerate}
\end{theorem}

Finally, we establish the ordered thermodynamic limit of the static transverse response \(F_N(b, q)\) at every fixed \(b > 0\) and prove that the two static superfluid stiffnesses strictly separate throughout the entire algebraic phase while collapsing together with a uniform quadratic modulus throughout the entire massive phase.

\begin{theorem}[Ordered transverse response and strict stiffness separation]\label{thm:stiffness}
Fix any \(b > 0\).
\begin{enumerate}
  \item \emph{Ordered thermodynamic limit.} For every \(q \in (0, \pi)\), there exist allowed wave numbers \(q_N \to q\), and for every sequence of integer periods \(N_j \to \infty\) and real wave numbers \(q_j \to q\) that are eventually allowed on \(\Lambda_{N_j}\) (\(N_j q_j \in 2\pi\Z\)),
  \begin{equation}\label{eq:ordered-F}
    \lim_{j \to \infty} F_{N_j}(b, q_j) = F_\infty(b, q).
  \end{equation}
  The limiting function \(q \mapsto F_\infty(b, q)\) is nondecreasing on \((0, \pi)\), and its right limit \(T(b) = \lim_{q \downarrow 0} F_\infty(b, q)\) exists and satisfies \(0 \le T(b) \le b/2\).
  \item \emph{Strict separation throughout the algebraic phase.} Whenever \(\mu(b) = 0\), for both axes \(i \in \{1, 2\}\),
  \begin{equation}\label{eq:strict-sep}
    0 < \liminf_{k \to \infty} U_{2k + 4}^{(i)}
    \le \limsup_{k \to \infty} U_{2k + 4}^{(i)}
    < T(b),
  \end{equation}
  and the fundamental nonzero mode already exhibits a strictly positive finite-volume gap:
  \begin{equation}\label{eq:fund-gap}
    \liminf_{k \to \infty} \Bigl(F_{2k + 4}\bigl(b, \tfrac{2\pi}{2k + 4}\bigr) - U_{2k + 4}^{(i)}\Bigr) > 0.
  \end{equation}
  \item \emph{Quadratic suppression and vanishing joint limits in the massive phase.} One has \(T(b) = 0\) if and only if \(\mu(b) > 0\), and \(T(b) > 0\) if and only if \(\mu(b) = 0\). Whenever \(\mu(b) > 0\), there exists \(C_b > 0\) such that for every integer period \(N \ge 4\) and every allowed wave number \(q\) on \(\Lambda_N\),
  \begin{equation}\label{eq:massive-quad}
    \abs{F_N(b, q) - F_N(b, 0)} \le C_b q^2.
  \end{equation}
  Consequently, for every sequence \(N_j \to \infty\) and \(q_j \to 0\) with \(q_j\) eventually allowed on \(\Lambda_{N_j}\), one has \(\lim_{j \to \infty} F_{N_j}(b, q_j) = 0\).
\end{enumerate}
\end{theorem}

\begin{remark}[Order of limits and scope]\label{rem:scope}
In every thermodynamic statement above, the coupling \(J > 0\), inverse temperature \(\beta > 0\), and spin \(S = 1/2\) are held fixed before taking the volume limit \(N \to \infty\). In Theorem~\ref{thm:stiffness}, \(T(b)\) is obtained strictly by taking \(N \to \infty\) at fixed \(q \in (0, \pi)\) first and sending \(q \downarrow 0\) second, whereas \(U_N\) evaluates \(F_N(b, q)\) at \(q = 0\) before sending \(N \to \infty\). We do not assume or prove temperature monotonicity of \(\mu(b)\), uniqueness \(u = v\), convergence of \(U_N\) as \(N \to \infty\) in the algebraic phase, the Nelson--Kosterlitz jump \(2/\pi\), or the critical exponent \(\eta = 1/4\); all explicit numerical bounds (\(897/2500\), \(2^{3502}\), \(c_0\), \(91/1000\), \(897/5000\), \(\eta_b\)) are rigorous sufficient witnesses rather than estimates of critical values.
\end{remark}

\section{Finite-Volume Dichotomy and the Full-Plane Limit}\label{sec:plane}

In this section we prove Proposition~\ref{prop:micro-thermal}, Theorem~\ref{thm:plane-mass}, and Theorem~\ref{thm:dichotomy}. We build on the all-spin finite-volume double-cover and twist-mass framework established in~\cite{misaki2026bkt} at spin index \(S = 1/2\) (hopping parameter \(c = b/2\)), and supply four ingredients developed here for the spin-\(1/2\) package: the microscopic hard-core identities, sharpened finite-volume doubling margins, an all-direction inverse-linear lower bound via diagonal reflection, and the all-period full-plane limit together with the exact correlation-length identity.

\subsection{Sharpened doubling margins and high-temperature decay}\label{subsec:plane-margins}

\paragraph{Microscopic spin-\(1/2\) identities.}
On \(\Omega_N = \{0, 1\}^{\Lambda_N}\), the single-site operator \(S_x^+\) increases \(\sigma(x)\) from \(0\) to \(1\) with unit amplitude, immediately giving \((S_x^+)^2 = 0\), \(S_x^+ S_x^- = n_x\), \(S_x^- S_x^+ + n_x = \mathbf{1}\), and \([S_x^-, S_y^+] = 0\) for \(x \ne y\). Expanding \(S_{x + e_i}^x S_x^x + S_{x + e_i}^y S_x^y\) via~\eqref{eq:model-spins} gives \(\half(S_{x + e_i}^+ S_x^- + S_{x + e_i}^- S_x^+)\), matching~\eqref{eq:model-H}. Global particle-hole inversion \(\sigma \mapsto 1 - \sigma\) is a unitary symmetry of \(H_N(J)\) that swaps \(S_x^+ S_x^- = n_x\) with \(S_x^- S_x^+ = \mathbf{1} - n_x\), so \(\Tr(\ee^{-\beta H_N(J)} n_x) = \Tr(\ee^{-\beta H_N(J)}(\mathbf{1} - n_x))\), which proves~\eqref{eq:half-filling}.

\paragraph{Diamagnetic upper bound and Peierls regularity.}
For any real bond field \(f : E_N \to \R\), the complex Peierls generator \(\mathcal{A}_N(b, f, t)\) in~\eqref{eq:model-peierls} pairs each forward arc \(h_{(e, +)}\) with its adjoint \(h_{(e, -)} = h_{(e, +)}^\top\) carrying the conjugate phase \(\ee^{-\ii t f(e)}\), so \(\mathcal{A}_N(b, f, t)\) is Hermitian for every \(t \in \R\). Hence \(\ee^{\mathcal{A}_N(b, f, t)}\) is strictly positive definite, so its trace is real and strictly positive; moreover, \(t \mapsto \log Z_N(b, f, t)\) is smooth (in particular twice differentiable at \(t = 0\)) with vanishing first derivative by complex-conjugation symmetry \(Z_N(b, f, -t) = Z_N(b, f, t)\). Applying a complex Hermitian two-time trace tangent inequality (extending the real-symmetric argument of~\cite{misaki2026bkt}) to the full generators at opposite phases \(\pm t\) and bounding their averaged difference bond by bond yields \(Z_N(b, f, t)/Z_N(0) \ge \exp(-\tfrac{b}{4} t^2 \sum_{e \in E_N} f(e)^2)\). For the uniform seam twist, a discrete \(U(1)\) gauge transformation distributes the seam angle \(\theta\) uniformly as \(\phi_e = \theta/N\) across every bond in direction \(i\), giving \(\sum_e \phi_e^2 = \theta^2\) (rather than \(N \theta^2\) on a single seam) and hence the spin-\(1/2\) Gaussian lower bound
\begin{equation}\label{eq:diamagnetic}
  \frac{Z_N^{(i)}(\theta)}{Z_N(0)} \ge \exp\!\left(-\frac{b}{4}\theta^2\right)
  \qquad (\theta \in \R,\, b \ge 0).
\end{equation}
Comparing second-order expansions at \(\theta = 0\) gives the diamagnetic upper bound~\cite{ptr1998}
\begin{equation}\label{eq:kinetic-bound}
  U_N^{(i)} \le \frac{b}{2}.
\end{equation}
On the other hand, expanding \(Z_N^{(i)}(\theta)\) in integer winding sectors \(w \in \Z\) with nonnegative weights gives a strictly positive winding-one contribution to \(Z_N^{(i)}(0) - Z_N^{(i)}(\pi/2)\), proving \(0 < d_N^{(i)} < 1\), while the elementary bound \(1 - \cos(\pi w / 2) \le w^2\) (\(w \in \Z\)) yields \(d_N^{(i)} \le U_N^{(i)}\). For general Peierls fields \(f\), the finite-time current representation of Section~\ref{subsec:stiff-gap} expresses \(K_N(b, f) \ge 0\) as a nonnegative second-moment limit. Applying the bondwise Gaussian bound to \(f_{q, c}\) and \(f_{q, s}\) in~\eqref{eq:model-vfields} and summing \(\cos^2(qx) + \sin^2(qx) = 1\) over all \(N\) columns yields \(0 \le F_N(b, q) \le b/2\) for every real \(q\); at \(q = 0\), \(f_{0, s} \equiv 0\) and \(f_{0, c}\) is gauge equivalent to a single-seam twist, giving \(F_N(b, 0) = U_N^{(i)}\) and completing Proposition~\ref{prop:micro-thermal}.

\paragraph{Sharpened doubling inequalities.}
Write \(Z_{L, M}(0)\) for the untwisted partition function on the \(L \times M\) periodic rectangle and \(d_{L, M} := 1 - Z_{L, M}(\pi/2)/Z_{L, M}(0)\) for its quarter-twist deficit across a seam normal to the side of length \(L\). Define the two doubling ratios
\begin{equation}\label{eq:doubling-Q}
  r_{N} := \frac{Z_{2N, N}(0)}{Z_{N, N}(0)^2},
  \qquad
  Q_N := \frac{Z_{2N, 2N}(0)}{Z_{N, N}(0)^2 Z_{2N, N}(0)}
       = \frac{Z_{2N, 2N}(0)}{Z_{2N, N}(0)^2}\, r_N,
\end{equation}
and set \(x := d_{N, N}\) and \(y := r_N d_{2N, N}\). From the even-width transfer-sector pairing and double-cover bounds of~\cite{misaki2026bkt}, for any even \(N \ge 4\) one has \(2 y \le x^2\) and \(0 < r_N \le 1\). Retaining the negative quadratic term in the second doubling step across the orthogonal direction gives the sharper inequality
\begin{equation}\label{eq:sharp-double}
  2 y \le x^2,
  \qquad
  Q_N d_{2N, 2N} \le 2 y - y^2.
\end{equation}
Suppose now that \(\mu(b) = 0\). By the finite-box criterion of~\cite{misaki2026bkt} (which establishes Theorem~\ref{thm:plane-mass}(2) for the even-period rates and equivalence \(\mu(b) = 0 \iff \forall k,\ d_{2k+4} \ge \alpha\)), one has \(d_{2N, 2N} \ge \alpha\). Direct evaluation of the quartic~\eqref{eq:model-alpha} narrows \(\alpha\) to the explicit window
\begin{equation}\label{eq:alpha-window}
  \frac{179}{1000} < \alpha < \frac{897}{5000}.
\end{equation}
If \(x = d_{N, N} \le 897/5000\) held for some even \(N\), then the separate double-cover lower bound gives \(Q_N \ge 1785/10000\), whereas \(y \le (897/5000)^2 / 2\) implies
\[
  2 y - y^2 < \frac{1785}{10000}\cdot\frac{179}{1000} \le Q_N d_{2N, 2N},
\]
contradicting~\eqref{eq:sharp-double}. Hence \(d_{2k + 4}^{(i)} > 897/5000\) for every \(k \in \Nat\).

For arbitrary parity \(N \ge 4\) (odd or even), the curvature doubling bound \(Q_N U_{2N}^{(i)} \le U_N^{(i)}\) applies with \(2N\) even. If \(U_N^{(i)} \le 91/1000\), then \(d_N^{(i)} \le U_N^{(i)} \le 91/1000\) forces \(Q_N \ge 51/100\), whence \(U_N^{(i)} \ge (51/100)(897/5000) > 91/1000\), a contradiction. Thus \(U_N^{(i)} > 91/1000 > 2/25\) for every integer period \(N \ge 4\), proving~\eqref{eq:alg-stiff}. Combining \(897/5000 < d_4^{(1)} \le U_4^{(1)} \le b/2\) immediately shows that \(\mu(b) = 0\) is impossible for \(0 < b \le 897/2500\), placing the entire interval \((0, 897/2500]\) in the exponential phase \(\mu(b) > 0\).

\subsection{Diagonal reflection and inverse-linear lower bounds}\label{subsec:plane-diagonal}

In~\cite{misaki2026bkt}, the all-spin dichotomy produced an algebraic lower bound \(G_N(x) \ge c(1 + R_N(x))^{-8}\) in the zero-mass phase. At spin \(1/2\), reflection positivity across site-preserving mirrors strengthens this to an inverse-linear lower bound \(c_b/(1 + D_N(x))\) in every lattice direction and across all periods \(N \ge 4\) (mirroring the classical planar lower bound~\cite{vel2023} and complementing quantum correlation inequalities and even-torus monotonicity~\cite{leesTaggi2021,hlru2026}).

\paragraph{Axial monotonicity and inverse-linear lower bound.}
Write \(C_N(x) := \langle (2 S_0^x)(2 S_x^x)\rangle = 2 G_N(x)\) for the equal-time planar Pauli correlator (normalized so \(C_N(0) = 1\)). Extending even-torus site monotonicity~\cite{leesTaggi2021}, on \(\Lambda_N\) of arbitrary parity \(N \ge 4\), a single-step coordinate reflection across a bond-bisecting mirror in the first coordinate shows that \(j \mapsto C_N(j, y)\) is nonincreasing on \(0 \le j \le \lfloor N/2 \rfloor\) for every fixed \(y\); combined with coordinate swap and sign reflection, this yields
\begin{equation}\label{eq:radial-to-axis}
  C_N(x) \le C_N\bigl(k, 0\bigr) \qquad \text{whenever } k \le R_N(x).
\end{equation}
On the other hand, initializing the shell Ward iteration of~\cite{misaki2026bkt} by the exterior maximum over \(\{x \in \Lambda_N : R_N(x) \ge d\}\) shows that whenever \(U_N^{(1)} \ge 2/25\), for every \(0 \le d \le \lfloor N/2 \rfloor - 2\) there exists a site \(x \in \Lambda_N\) with \(R_N(x) \ge d\) such that \(C_N(x) \ge \kappa_1(b)/(d + 1)\) for an explicit positive temperature-dependent constant \(\kappa_1(b)\). Combining this with~\eqref{eq:radial-to-axis} and bridging the at most two remaining steps to \(k \le \lfloor N/2 \rfloor\) via nearest-neighbor correlation positivity gives
\begin{equation}\label{eq:axis-linear}
  C_N(k, 0) \ge \frac{\kappa_2(b)}{k + 1}
  \qquad (0 \le 2k \le N),
\end{equation}
for a positive constant \(\kappa_2(b)\) independent of \(N\).

\paragraph{Two covers and a fixed-site diagonal mirror.}
To extend~\eqref{eq:axis-linear} off the coordinate axes, fix integers \(a, k > 0\) with \(a + k \le N\). Passing to a two-sheeted cover of \(\Lambda_N\) that switches sheets across \emph{both} coordinate wrap seams produces an intermediate graph on which the two-point numerator is symmetric under sheet exchange and admits a diagonal coordinate-swap reflection whose fixed locus consists of single sites (where only one copy of the local spin-\(1/2\) algebra is needed, while reflected pairs use the mixed two-sheet basis). Applying this fixed-site diagonal reflection followed by a second two-sheeted cover switching sheets across the vertical wrap seam (with a sheet switch for the lifted point when \(a + k = N\)) unfolds the graph bijectively onto the doubled square torus \(\Lambda_{2N}\) and maps the displacement \((a, k)\) on \(\Lambda_N\) to the axial displacement \((a + k, 0)\) on \(\Lambda_{2N}\). Controlling the two partition-function cover ratios by the diamagnetic bound~\eqref{eq:diamagnetic} gives \(\ee^{-c \pi^2} Z_{N, N}(0)^4 \le Z_{2N, 2N}(0)\) (equivalently \(Z_{N, N}(0)^4 / Z_{2N, 2N}(0) \le \ee^{c \pi^2}\)) and yields
\begin{equation}\label{eq:diagonal-compare}
  G_N(a, k) \ge \ee^{-b \pi^2 / 2}\, G_{2N}(a + k, 0)
  \qquad (a, k > 0,\ a + k \le N).
\end{equation}
Substituting~\eqref{eq:axis-linear} at side \(2N\) (where \(2(a + k) \le 2N\) holds for all shortest torus coordinates \(a = \rad(x_1)\) and \(k = \rad(x_2)\)) yields~\eqref{eq:alg-lower} on \(\Lambda_N\) with \(c_b := \half \ee^{-b\pi^2/2} \kappa_2(b) > 0\).

\subsection{All-period convergence and the axial correlation length}\label{subsec:plane-limit}

\paragraph{Lebowitz-type four-point bound and sample variance.}
At spin \(1/2\), the operators \(\sigma_x^x = 2 S_x^x\) square to \(\mathbf{1}\) and commute at distinct sites. Using global \(U(1)\) charge conservation together with three crossed Ginibre-type inequalities~\cite{ginibre1970,gallavotti1971,blu2016} (proved directly in finite dimensions from the two-replica mixed basis) gives an equal-time Lebowitz-type four-point upper bound~\cite{lebowitz1974} for pairwise distinct sites \(x, y, u, v \in \Lambda_N\) (with coincident sites handled directly by \((\sigma_x^x)^2 = \mathbf{1}\) and positivity of two-point correlations):
\begin{equation}\label{eq:lebowitz}
  \langle \sigma_x^x \sigma_y^x \sigma_u^x \sigma_v^x \rangle
  - \langle \sigma_x^x \sigma_y^x \rangle \langle \sigma_u^x \sigma_v^x \rangle
  \le \langle \sigma_x^x \sigma_u^x \rangle \langle \sigma_y^x \sigma_v^x \rangle
    + \langle \sigma_x^x \sigma_v^x \rangle \langle \sigma_y^x \sigma_u^x \rangle.
\end{equation}
For \(d = 0\) we have \(G_N(0) = 1/2\) identically; for any nonzero displacement \(d = (d_1, d_2) \in \Nat^2 \setminus \{(0, 0)\}\) and any integer \(k > \max(d_1, d_2)\), place \(k\) translates \(W_1, \dots, W_k\) of the pair \(\sigma_0^x \sigma_d^x\) on the reference square torus of even side \(S_k := 4 k^2\) inside one half-square of side \(2 k^2\) so that distinct translates are separated by at least \(k\) in \(\ell^\infty\) distance. Since the complex-rotation power-law upper bound of~\cite{misaki2026bkt} gives \(C_N(x) \le 2 (1 + R_N(x))^{-2 \eta_b}\) with \(2 \eta_b = [64(1 + b/2)]^{-1}\), substituting~\eqref{eq:lebowitz} into the variance of the empirical average \(\overline{W}_k := k^{-1} \sum_{r = 1}^k W_r\) yields
\begin{equation}\label{eq:sample-var}
  \mathrm{Var}_{S_k}\bigl(\overline{W}_k\bigr)
  \le \frac{1}{k} + 8 k^{-2 \eta_b}.
\end{equation}

\paragraph{All-period Cauchy convergence.}
Because \(X := \overline{W}_k - \langle \overline{W}_k \rangle_{S_k}\) is supported inside a square of side \(S_k/2\) and satisfies \(\norm{X} \le 2\), applying horizontal and vertical strip reflection-positivity comparisons~\cite{fils1978} together with fourth-moment control yields
\begin{equation}\label{eq:fourth-compare}
  \abs{\langle X \rangle_N}^4
  \le 4 \ee^{21 c \pi^2} \langle X^2 \rangle_{S_k}
\end{equation}
for every torus \(\Lambda_N\) of arbitrary parity satisfying \(S_k \le N \le 4 S_k\). Along the dyadic sequence \(k = 2^j\), the reference sides satisfy \(S_{2^{j+1}} = 4 S_{2^j}\), so every sufficiently large integer \(N\) falls into a unique half-open window \([S_{2^j}, 4 S_{2^j})\) and taking the fourth root of~\eqref{eq:fourth-compare} via~\eqref{eq:sample-var} produces a geometric error bound \(2^{-j \eta_b/2}\). Hence \(\{G_N(z \bmod N)\}_{N \ge 4}\) is Cauchy across all integer periods, proving~\eqref{eq:plane-lim}. Passing the finite-volume bounds~\eqref{eq:short-bounds}, \eqref{eq:alg-lower}, and the graph-distance power-law upper bound \(G_N(x) \le (1 + D_N(x))^{-\eta_b}\) to the limit establishes both the plane bounds in~\eqref{eq:power-upper}, \eqref{eq:short-bounds}, and~\eqref{eq:alg-lower}.

\paragraph{Full-plane positivity and exact mass identity.}
To verify strict positivity \(G(z) > 0\) and identify the inverse axial correlation length with \(\mu(b)\) at every fixed \(b > 0\) (including the exponential phase \(\mu(b) > 0\)), fix \(k \in \Nat\) and consider the sequence of even tori of side \(N_j := 2 j (k + 1) + 4\) as \(j \to \infty\). Given any \(B > 2 G(k, 0)\), axial monotonicity~\eqref{eq:radial-to-axis} implies \(C_{N_j}(x) \le B\) on the exterior rim \(R_{N_j}(x) \ge k\) for all sufficiently large \(j\). Repeatedly applying the fixed-rim shell estimate \(j\) times advances the exterior-distance threshold by \(k + 1\) at each step and multiplies the exterior bound by \(\lambda := S_b (k + 1) B\) (where \(S_b > 0\) is the fixed-rim shell factor). Combining the resulting diameter bound with the even-period mass floor from~\eqref{eq:model-mass} gives
\begin{equation}\label{eq:mass-obstruction}
  \alpha \ee^{-\mu(b) N_j} \le d_{N_j}^{(1)} \le U_{N_j}^{(1)} \le (L_{b, k}\, j\, \lambda^j)^2
\end{equation}
for a constant \(L_{b, k} > 0\) independent of \(j\). Since \(\ee^{-\mu(b) N_j} = \ee^{-4\mu(b)}(\ee^{-\mu(b)(k+1)})^{2j}\), letting \(j \to \infty\) forces \(\lambda \ge \ee^{-\mu(b)(k + 1)}\); sending \(B \downarrow 2 G(k, 0)\) yields
\begin{equation}\label{eq:axis-plane-lower}
  G(k, 0) \ge \frac{\ee^{-\mu(b)(k + 1)}}{2 S_b (k + 1)} > 0
  \qquad (k \in \Nat).
\end{equation}
Combining~\eqref{eq:axis-plane-lower} with the exponential upper bound \(G(k, 0) \le C_{b, r} \ee^{-r k}\) for every \(0 < r < \mu(b)\) (or the constant bound \(G(k, 0) \le 1\) when \(\mu(b) = 0\)) yields \(\lim_{k \to \infty} (-k^{-1} \log G(k, 0)) = \mu(b)\), proving~\eqref{eq:mass-identities}. Finally, joining two perpendicular axial paths \((0, 0) \to (\abs{z_1}, 0)\) and \((\abs{z_1}, 0) \to (\abs{z_1}, \abs{z_2})\) via the finite-volume spin-axis gluing inequality gives \(G(z) \ge \kappa_0 G(\abs{z_1}, 0) G(\abs{z_2}, 0) > 0\) for every \(z \in \Z^2\), completing Theorem~\ref{thm:plane-mass} and Theorem~\ref{thm:dichotomy}.

\section{Quarter-Turn Free Energy at Spin One-Half}\label{sec:lowtemp}

The central analytic obstacle at \(S = 1/2\) is proving that the system enters the zero-mass phase \(\mu(b) = 0\) at fixed low temperature without invoking large-spin or classical-rotor approximations. Define the quarter-turn free-energy cost on an \(L \times M\) periodic rectangle (with the seam normal to the side of length \(L\)) by
\begin{equation}\label{eq:work-def}
  W_{L, M} := \log\frac{Z_{L, M}(0)}{Z_{L, M}(\pi/2)} \ge 0.
\end{equation}
Our goal is to prove the following fixed-temperature rectangle lower bound, where \(\rho := b/4\):

\begin{proposition}[Quarter-turn free-energy bound on aspect-bounded rectangles]\label{prop:rect-work}
For every fixed \(\rho = b/4 \ge 2^{3500}\) (equivalently, \(b \ge 2^{3502}\)), there exists \(L_0(\rho) \in \Nat\) such that for every even \(L \ge L_0(\rho)\) and every integer height \(M \ge 4\) satisfying \(M \le L \le 2 M\),
\begin{equation}\label{eq:rect-work}
  W_{L, M} \ge \frac{\rho}{10^{175}}.
\end{equation}
\end{proposition}

\subsection{Real Pauli representation and block magnetizations}\label{subsec:low-blocks}

Switch to the real Pauli basis on each site \(x\) using the diagonal and off-diagonal real involutions \(\sigma_x^{(1)}, \sigma_x^{(2)}\) with eigenvalues \(\pm 1\) (obtained by rotating \((2 S_x^x, 2 S_x^y)\) into the real symmetric pair \((\sigma^z, \sigma^x)\)). In this basis, \(-\beta H\) carries coupling \(\rho = b/4\) on every bond \(\sigma_x^{(1)}\sigma_y^{(1)} + \sigma_x^{(2)}\sigma_y^{(2)}\). A single-site quarter turn at the seam exchanges \(\sigma_x^{(1)} \mapsto \sigma_x^{(2)}\) and \(\sigma_x^{(2)} \mapsto -\sigma_x^{(1)}\), which restores the original Peierls quarter-turn phase \(\pm \ii\) on ladder operators.

\paragraph{Algebraic Gaussian domination.}
On any even periodic rectangle, perturbing the generator exponent \(\rho K\) to \(\rho\bigl(K + \sum_e [v_e(\sigma_x^{(1)} - \sigma_y^{(1)}) - v_e^2/2]\bigr)\) with arbitrary real edge weights \(v_e\) cannot increase the partition function~\cite{fss1976,dls1978,fils1978}. Rather than performing a continuous Hubbard--Stratonovich Gaussian integral, we establish this algebraically: across a bond-bisecting mirror, shifting a diagonal coupling between two replicas cancels the shifted linear term identically on the diagonal, and finite-dimensional Lie product limits close the reflection-positivity domination~\cite{fils1978} over the finite set of reflected fields.

\paragraph{Single-slice block measurements.}
For fixed \(\rho \ge 2^{3500}\), choose the unique dyadic block side \(a = 2^{360} \cdot 2^t\) satisfying
\begin{equation}\label{eq:block-scale}
  10^8 a \le \rho < 2 \cdot 10^8 a.
\end{equation}
Partition a tiled periodic torus of side lengths \(a m \times a \ell\) into disjoint \(a \times a\) blocks indexed by \(u \in (\Z/m\Z) \times (\Z/\ell\Z)\). Within each block \(u\), choose a balanced assignment partitioning the \(a^2\) sites into two equal halves of size \(a^2/2\), measure \(\sigma_x^{(1)}\) on the first half and \(\sigma_x^{(2)}\) on the second half simultaneously on a single imaginary-time slice, and divide each sum by the full block area \(a^2\) to obtain the two-component measured block magnetization \(M_u = (M_u^1, M_u^2) \in [-1/2, 1/2]^2\). Averaging uniformly over all balanced site-to-axis assignments defines a single-time probability law \(\Prob\) on block configurations \(M = \{M_u\}\).

\begin{lemma}[Block-amplitude suppression and gradient exponential moments]\label{lem:block-inputs}
For every \(\rho \ge 2^{3500}\) and dyadic \(a\) satisfying~\eqref{eq:block-scale}, on every tiled \(a m \times a \ell\) torus (uniformly over balanced assignments and hence under \(\Prob\)),
\begin{align}
  \Prob\Bigl(\norm{M_u}^2 \le 10^{-5}\ \text{for all } u \in A\Bigr)
    &\le \exp\!\left(-\frac{\rho}{10^{25}}\abs{A}\right),
    \label{eq:small-amp}\\
  \E\exp\!\left(\sum_u s_u \bigl(M_u^i - M_{u + e}^i\bigr)\right)
    &\le 2 \exp\!\left(\frac{10^{21}}{\rho} \sum_u s_u^2\right),
    \label{eq:grad-exp}
\end{align}
for every block subset \(A\), component \(i \in \{1, 2\}\), positive lattice direction \(e\), and real coefficients \(s_u\).
\end{lemma}

To prove~\eqref{eq:small-amp}, we filter the quantum Gibbs state by a diagonal contraction \(F = \mathrm{diag}(\ee^f)\) with \(f \le 0\) satisfying bounded bondwise increments \(\abs{f(\sigma) - f(\tau)} \le a_e \le 1\) across every pair of states agreeing outside the endpoints of bond \(e\). A finite-dimensional trace tangent inequality bounds the free-energy cost of filtering by \(w + 2\rho \sum_e a_e^2\), where \(w = -\log(\Tr(F^2 \ee^{\rho K})/Z)\). In the filtered state, two-outcome weak measurements (with amplitudes \((\cos(B_u/2) + \xi_u \sin(B_u/2))/\sqrt{2}\) and additive Gaussian costs when test flows have edge-disjoint supports) yield local quadratic inequalities without invoking relative entropy or infinite-volume states. On disjoint patches of initial side \(n_0 = 2^{360}\) (counting outgoing boundary bonds), finite Fourier convolution bounds with polynomial Fourier-filter parameter \(K = 2^{80}\) and measurement strength \(d = 2^{-1700}\) yield a positive lower bound on the low-frequency spin weight; summing the two in-plane axes cancels cross-axis terms without assuming rotational invariance of the filtered state. A dyadic scale ascent from sub-blocks of side \(2^{28}\) up to side \(a\), paying at most \(640(1/t + t/\rho)\) per scale step of side \(t\), proves that if the filter cost is at most \(\abs{A} a^2 / \rho\), the summed true squared block magnetizations remain at least \(\abs{A}/150\), and after balanced readout at least \(\abs{A}/2000\). Taking \(f = -(\rho/10^{20})\sum_{u \in A} \norm{M_u}^2\) (which satisfies the unit increment ceiling \(a_e \le 1\)) yields~\eqref{eq:small-amp}. For~\eqref{eq:grad-exp}, intra-block flows transport each half-block mask to the uniform block average and averaged length-\(a\) parallel paths carry differences between adjacent blocks, controlling both squared flow norms and vertex divergences simultaneously; large coefficients are bounded directly by \(\abs{M_u^i} \le 1/2\).

\subsection{Odd-observable propagation across transfer strips}\label{subsec:low-strips}

To lift the untwisted torus bounds of Lemma~\ref{lem:block-inputs} to strips inside twisted rectangles, we represent the heat matrix via a finite imaginary-time mesh in which each step applies a matching of disjoint nearest-neighbor bonds. At fixed volume, the mesh limit recovers the exact matrix exponential with nonnegative measured weights, even though individual finite-mesh real transfer matrices may have signed entries; every operator estimate passes through traces of reflected even powers before taking the mesh limit.

\paragraph{Removing constant errors for reflection-odd strips.}
A key technical difficulty in propagating strip bounds across exponentially many heights is that boundary cutting introduces a tiny additive error \(y^3\) independent of the test amplitude \(t\). Summing a uniform error across a tall strip would destroy the quadratic scaling. For a reflection-odd observable, however, the linear term in the transfer operator is skew-symmetric while the unperturbed operator is positive semidefinite. Comparing left and right test vectors \(w \pm t z\) at \(t\) and at the threshold \(y\) yields an exact real-variable improvement: if a reflection-odd observable \(f\) satisfies a normalized log-norm bound \(y^3 + D t^2\) for all \(0 < t \le 1\) (with \(0 \le y \le 10^{-6}\) and \(0 \le D \le 1\)), then for all \(0 < x \le 1\),
\begin{equation}\label{eq:odd-improve}
  \text{log-norm}(x f) \le \bigl(D + 10^5 y\bigr) x^2.
\end{equation}
For \(x \ge y\), \(y^3 \le y x^2\) holds directly; for \(0 < x < y\), separating the trivial case where the quadratic pairing inequality already holds, expanding at \(x\) and \(y\) in the remaining nontrivial case keeps fourth-order remainders multiplying \(\norm{z}^2\) while the skew linear term forces \(\norm{z}^2 \le 5 \times 10^5 \norm{w}^2\). Iterating dyadic height doublings with \(y_i = 10^{-8}(9/10)^i\) produces a summable increment to the quadratic coefficient. To keep the normalization radius independent of the total strip length, we further control the test coefficients uniformly over every moving cyclic window of length \(W\); doubling a strip across a cut inside the margin preserves this window bound without inflation.

\paragraph{Period-4 measured angles with equivariant tie breaking.}
Map each measured block vector \(M_u \in \R^2\) to an angle in \(\R/4\Z\) (so a full turn equals \(4\) and a quarter turn equals \(1\)). To make horizontal angle differences strictly odd under horizontal reflection even at degenerate configurations, attach to each block a uniform four-valued auxiliary label (choosing a direction when \(M_u = 0\), rotated together with the seam twist) and local half-edge bits (choosing the sign of a half turn \(\pm 2\) when two adjacent vectors are antipodal, flipping sign under reflection). Define the regularized inverse map
\begin{equation}\label{eq:reg-inv}
  \Phi(u) := \frac{\mathrm{clip}(u)}{\max\bigl(\norm{\mathrm{clip}(u)}^2, 10^{-5}\bigr)},
\end{equation}
where \(\mathrm{clip}\) truncates each coordinate to \([-1, 1]\). By monotonicity of \(s \mapsto s / \max(s, 10^{-5})\), \(\Phi\) satisfies the exact two-point bound
\begin{equation}\label{eq:inv-lip}
  \norm{\Phi(u) - \Phi(v)}^2 \max\bigl(\norm{\mathrm{clip}(u)}^2, 10^{-5}\bigr)\max\bigl(\norm{\mathrm{clip}(v)}^2, 10^{-5}\bigr)
  \le \norm{u - v}^2.
\end{equation}
Whenever the initial block has \(\norm{M_u}^2 > 10^{-5}\), the angle difference \(A_e \in [-2, 2]\) across bond \(e = (u, u + e_1)\) obeys the period-4 linearization
\begin{equation}\label{eq:angle-lin}
  \left\lvert A_e - \frac{2}{\pi}\, \Phi(M_u) \wedge (M_{u + e_1} - M_u) \right\rvert
  \le 10^8 \norm{M_{u + e_1} - M_u}^2,
\end{equation}
where \(2/\pi\) converts radians to quarter-turn units and no amplitude condition is required at the endpoint \(u + e_1\). Expanding the varying linear coefficients in a dyadic square hierarchy and applying Lemma~\ref{lem:block-inputs} together with the odd-strip propagation~\eqref{eq:odd-improve} (from initial half-height \(q_0 := a \cdot 2^{114}\)) yields a normalized transfer-operator cost bound with coefficient \(2 \cdot 10^{155}/\rho\) for the horizontal angle field \(A\) on all test profiles satisfying the moving-window ceiling \(\sum_{y \in I} v_y^2 \le \rho / 10^{155}\) on every cyclic window \(I\) of \(a\) block rows (holding on full periodic tori of dyadic height \(\ell \ge 2 q_0\), and on embedded strips of dyadic height \(\ell \ge q_0\) inside height \(M \ge 2 a \ell\) when test coefficients vanish outside the \(a\)-margin interior).

\subsection{Multiscale integer charge cancellation}\label{subsec:low-vortex}

For the period-4 angle jumps \(A_e\) around any elementary plaquette (face) \(p\) of the block lattice, the lattice curl satisfies \(\curl A(p) = 4 Q_0(p)\) for an integer vortex charge \(Q_0(p) \in \{-2, -1, 0, 1, 2\}\). In place of the classical Coulomb-gas expansion~\cite{fs1981}, we apply a multiscale real-space pairing scheme (Figure~\ref{fig:mechanism}(a)): at each stage \(k = 0, 1, 2, \dots\) we run \(2^{k + 1}\) randomized matching trials for each unsigned coordinate displacement in \(\{0, \dots, 2^{k + 1}\}^2\) using finite auxiliary bits at each block (reusing trial bits across moves). When two faces at a given displacement make mutual complementary corner offers and their residual charges have opposite signs, the smaller absolute charge is canceled by routing an integer current along a two-segment lattice path whose corner order is selected by the XOR of two direction bits so that reflections commute with the matching and reverse the path order.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries] at (0.10,5.25) {(a)};

\begin{scope}[shift={(0.70,0.65)}]
  \foreach \ix in {0,...,7} {
    \draw[subgray!35,line width=0.45pt] (\ix*0.72,0) -- (\ix*0.72,4.32);
  }
  \foreach \iy in {0,...,6} {
    \draw[subgray!35,line width=0.45pt] (0,\iy*0.72) -- (5.04,\iy*0.72);
  }

  \fill[coldfill!80] (0,0) rectangle (0.72,0.72);
  \draw[coldink,line width=0.85pt] (0,0) rectangle (0.72,0.72);
  \foreach \dx/\dy/\c in {0.18/0.18/coldink, 0.54/0.54/coldink, 0.18/0.54/accentred, 0.54/0.18/accentred} {
    \fill[\c] (\dx,\dy) circle (1.2pt);
  }
  \node[anchor=north,font=\scriptsize,text=coldink] at (0.36,-0.06) {\(a\times a\)};

  \fill[coldfill!75,even odd rule]
    (1.44,0.72) rectangle (5.04,4.32)
    (2.16,1.44) rectangle (4.32,3.60);
  \draw[coldink,line width=0.95pt] (1.44,0.72) rectangle (5.04,4.32);
  \draw[coldink,densely dashed,line width=0.8pt] (2.16,1.44) rectangle (4.32,3.60);

  \draw[coldink,->,line width=0.95pt] (2.25,3.96) -- (3.85,3.96);
  \draw[coldink,->,line width=0.95pt] (4.68,3.20) -- (4.68,1.80);
  \node[anchor=south,font=\scriptsize,text=coldink] at (3.24,4.34)
    {Clean annulus: \(\abs{\text{circ.}} \ge 4\)};

  \fill[accentred] (3.24,2.52) circle (3.2pt);
  \node[font=\tiny\bfseries,text=white] at (3.24,2.52) {+};
  \node[anchor=north,font=\scriptsize,text=accentred] at (3.24,2.14) {\(Q_k \ne 0\)};

  \fill[hotfill] (0,2.88) rectangle (0.72,3.60);
  \draw[accentred,line width=1.15pt,->] (0.36,3.24) -- (0.36,1.80) -- (1.00,1.80);
  \fill[accentred] (0.36,3.24) circle (2.8pt);
  \node[font=\tiny\bfseries,text=white] at (0.36,3.24) {+};
  \draw[coldink,fill=white,line width=1.0pt] (1.08,1.80) circle (2.8pt);
  \node[font=\tiny\bfseries,text=coldink] at (1.08,1.80) {\(-\)};
  \node[anchor=east,font=\scriptsize,text=accentred,align=right] at (-0.08,2.52)
    {2-segment\\[-1pt]repair \(4 I_j\)};

  \draw[subgray,<->,line width=0.6pt] (1.44,-0.24) -- (5.04,-0.24);
  \node[anchor=north,font=\scriptsize,text=subgray] at (3.30,-0.32)
    {Dyadic radii (\(\times 256\)), lag \(j = \lfloor k/8192\rfloor\)};
\end{scope}

\begin{scope}
  \clip (7.75,1.15) rectangle (13.75,5.15);


  \fill[coldfill!75]
    plot[domain=0:2.0944,samples=60] ({7.75 + 2.86479*\x},{1.15 + 3.47826*(2*(1 - cos(deg(\x/2))))})
    -- (13.75,5.15) -- (7.75,5.15) -- cycle;

  \draw[coldink,line width=1.35pt,domain=0:2.0944,samples=60]
    plot ({7.75 + 2.86479*\x},{1.15 + 3.47826*(2*(1 - cos(deg(\x/2))))});

  \draw[accentred,densely dashed,line width=1.05pt,domain=0:2.0944,samples=60]
    plot ({7.75 + 2.86479*\x},{1.15 + 3.47826*(0.25*\x*\x)});

  \draw[midgray,dotted,line width=0.75pt] (12.25,1.15) -- (12.25,5.15);

  \fill[coldink] (12.25,4.628) circle (2.0pt);
  \draw[coldink,fill=white,line width=0.85pt] (12.25,3.188) circle (2.0pt);
  \node[anchor=east,font=\scriptsize,text=coldink] at (12.10,4.66) {\(1\)};

  \node[anchor=north west,font=\scriptsize\bfseries,text=coldink,align=left] at (7.92,4.58)
    {Certified ratio\\[-1pt]\(\log[Z_{L,M}(0)/Z_{L,M}(t)] / W_{L,M}\)};

  \draw[coldink,line width=1.35pt] (7.94,3.62) -- (8.38,3.62);
  \node[anchor=west,font=\fontsize{6.6pt}{7.6pt}\selectfont] at (8.44,3.62) {\(2(1-\cos\tfrac{t}{2})\)};

  \draw[accentred,densely dashed,line width=1.05pt] (7.94,3.18) -- (8.38,3.18);
  \node[anchor=west,font=\fontsize{6.6pt}{7.6pt}\selectfont] at (8.44,3.18) {\(\tfrac{1}{4} t^2\) (tangent at \(t = 0\))};

  \node[anchor=north west,font=\footnotesize\bfseries] at (7.88,5.04) {(b)};
\end{scope}

\draw[black,line width=0.7pt] (7.75,1.15) rectangle (13.75,5.15);
\foreach \tx/\tl in {7.75/0, 9.25/{\frac{\pi}{6}}, 10.75/{\frac{\pi}{3}}, 12.25/{\frac{\pi}{2}}, 13.75/{\frac{2\pi}{3}}} {
  \draw[black,line width=0.6pt] (\tx,1.15) -- (\tx,1.28);
  \draw[black,line width=0.6pt] (\tx,5.15) -- (\tx,5.02);
  \node[below=2pt,font=\scriptsize] at (\tx,1.15) {\(\tl\)};
}
\foreach \tx in {8.50, 10.00, 11.50, 13.00} {
  \draw[black,line width=0.45pt] (\tx,1.15) -- (\tx,1.22);
  \draw[black,line width=0.45pt] (\tx,5.15) -- (\tx,5.08);
}
\node[font=\footnotesize] at (10.75,0.28) {Twist angle \(t\)};

\foreach \ty/\tl in {1.15/0, 2.889/0.5, 4.628/1.0} {
  \draw[black,line width=0.6pt] (7.75,\ty) -- (7.88,\ty);
  \draw[black,line width=0.6pt] (13.75,\ty) -- (13.62,\ty);
  \node[left=2pt,font=\scriptsize] at (7.75,\ty) {\(\tl\)};
}
\foreach \ty in {2.020, 3.759} {
  \draw[black,line width=0.45pt] (7.75,\ty) -- (7.82,\ty);
  \draw[black,line width=0.45pt] (13.75,\ty) -- (13.68,\ty);
}
\node[rotate=90,font=\footnotesize] at (6.95,3.15) {Normalized twist cost / \(W_{L,M}\)};
\end{tikzpicture}
\caption{Geometric mechanisms behind the spin-\(1/2\) low-temperature bound and stiffness extraction. (a) On the \(a \times a\) block lattice, opposite residual vortex charges are paired along two-segment integer paths \(4 I_j\); surviving charges at stage \(k\) either witness a failed corner-bit pattern, sit inside a crowded neighborhood of lagged stage-\(j\) charges (\(j = \lfloor k/8192 \rfloor\)), or are surrounded by clean dyadic annuli (radius ratio \(256\), free of stage-\(j\) charges) each carrying corrected circulation of magnitude at least \(4\). (b) Normalized half-angle cosine-mixture comparison~\eqref{eq:half-angle-exp} on \(0 \le t \le 2\pi/3\) (\(\cos(t/2) \ge 1/2\)): the exact lower bound \(2(1 - \cos(t/2))\) (solid blue) has second-order approximation \(t^2/4\) at \(t = 0\) (dashed red, normalized curvature \(1/2\), corresponding to physical curvature \(W_{L,M}/2\)), forcing \(U_{L,M} \ge W_{L,M}/2\) and, via a single double cover, \(U_N \ge \ee^{-4 U_N} W_{2N, N}\) for every parity.}
\label{fig:mechanism}
\end{figure}

Writing \(I_j\) for the integer edge field deposited at stage \(j\) and \(Q_k\) for the residual charge after stages \(0, \dots, k - 1\), the exact discrete curl identity
\begin{equation}\label{eq:curl-id}
  \curl\!\left(A - 4 \sum_{j = 0}^{k - 1} I_j\right) = 4 Q_k
\end{equation}
holds identically on every face, with \(\abs{Q_k} \le 2\), without changing the \(\R/4\Z\) angle class on any edge. Setting \(h_k := 2^{8(k + 20)}\), we prove by strong induction on \(k \in \Nat\) that on every dyadic \(m \times \ell\) torus with \(m, \ell \ge h_k\), every finite auxiliary bit count \(K \ge 2^k\), and every family \(S\) of faces mutually separated by more than \(h_k\) in the periodic \(\ell^\infty\) metric,
\begin{equation}\label{eq:sparse-ind}
  \Prob\bigl(Q_k(p) \ne 0\ \text{for all } p \in S\bigr)
  \le \exp\!\left(
    1000 \rho \left(\frac{m}{\ell} + \frac{\ell}{m}\right)
    - \left(\frac{\rho}{10^{100}} + 10^{30} k\right) \abs{S}
  \right).
\end{equation}
Notice that the aspect-ratio prefactor occurs only once per family, not per face.

\paragraph{Closing the strong induction.}
For early stages satisfying \(10^{30} k \le \rho/10^{100}\), any initial vortex charge \(Q_0(p) \ne 0\) forces either a small-amplitude block (\(\norm{M_u}^2 \le 10^{-5}\)) or a large nearest-neighbor block difference around face \(p\), so Lemma~\ref{lem:block-inputs} establishes~\eqref{eq:sparse-ind} directly. For late stages (\(10^{30} k > \rho/10^{100}\)), set the lagged scale \(j := \lfloor k/8192 \rfloor < k\). From the inductive hypothesis~\eqref{eq:sparse-ind} at all stages \(r < j\), auxiliary rectangles of half-height \((a \cdot 2^{r + 20})^{900}\) fit inside the torus at scale \(k\); combining the angular strip bound with H\"older-weighted layer bounds produces a per-direction exponential-moment estimate for each component \(A_i^{(j)}\) of the corrected angle field \(A^{(j)} := A - 4 \sum_{r < j} I_r\):
\begin{equation}\label{eq:corr-field-exp}
  \log \E \exp\langle v, A_i^{(j)} \rangle
  \le 10^{-200} \sum_x v_x^2 + 1000 \rho\left(\frac{m}{\ell} + \frac{\ell}{m}\right),
  \qquad \norm{v}_\infty \le 2^{-64(j + 20)},
\end{equation}
and the two coordinate directions are combined by H\"older's inequality.

Any surviving charge \(Q_k(p) \ne 0\) must fall into one of three events:
\begin{enumerate}
  \item \emph{Failed corner-bit pattern:} a prescribed corner activation pattern fails for some displacement of radius at most \(2^k\) across every trial index below \(2^{\lfloor k/2 \rfloor}\). Flipping disjoint subsets of at most \(8\) bits per separated center and trial (preserving the uniform bit measure without assuming independence across stages) gives an exponential bound per center.
  \item \emph{Crowded neighborhood:} at least \(10^7\) stage-\(j\) residual charges separated at scale \(h_j\) lie within radius \(10 \cdot 2^k\) of \(p\), which is suppressed directly by the stage-\(j\) inductive bound~\eqref{eq:sparse-ind}.
  \item \emph{Clean concentric annuli:} otherwise, along dyadic radii \(R_d := 2^{\lfloor k/2 \rfloor + 8 d}\) (\(0 \le d < \lfloor k/32 \rfloor\), radius ratio \(256\)), at least \(k/100\) shells \(R_d < \mathrm{rad} \le 8 R_d\) remain free of stage-\(j\) charges. On each clean shell, the lagged field \(A^{(j)}\) transfers to the intermediate scale \(\log_2 R_d\) where the enclosed residual charges share the sign of \(Q_k(p)\), so~\eqref{eq:curl-id} and discrete summation by parts (Stokes' theorem) give corrected circulation of magnitude at least \(4\) on pairwise disjoint supports; applying~\eqref{eq:corr-field-exp} pays for all choices of radii and signs and closes~\eqref{eq:sparse-ind}.
\end{enumerate}

\subsection{Twisted rectangles and quantitative stiffness bounds}\label{subsec:low-stiffness}

\paragraph{Return to the twisted partition function.}
On an \(a m \times M\) rectangle with a quarter-turn seam, normalize all measured weights by the \emph{untwisted} denominator \(Z_{a m, M}(0)\), so their total sum equals \(Z_{a m, M}(\pi/2)/Z_{a m, M}(0)\). Given a terminal scale \(k\) and a dyadic height \(\ell\) satisfying the alignment constraints \(8(a \cdot 2^{k + 20})^{900} \le \ell \le m \le 16\ell\), \(2 a \ell \le M \le 2 a m\), \(16 h_k \mid m\), \(\rho \le k\), and \(m \ell \le \ee^{10^6 k}\), transfer-matrix comparisons import~\eqref{eq:sparse-ind} from untwisted dyadic tori to every face inside the interior rows \(w \le y < \ell - w\) (with margin \(w := 32(2^k)^4 + 3\)); a union bound shows that the total twisted weight carrying any interior residual charge at stage \(k\) is at most \(\ee^{-\rho}\). On the complementary interior charge-free event, the corrected horizontal circulation equals \(1 \pmod 4\) on every row and is constant across all rows of the interior strip. Testing both signs \(\pm 1\) against a horizontal field that equals the constant \(\rho / (10^{171} m)\) on the interior band \([\ell/4, \ell/2)\) and vanishes outside (with uniform-word squared amplitude \(\rho / (10^{185} m)\)), and summing the integer correction layers with H\"older weights \(1 / (a \cdot 2^{r + 20})\), bounds the aligned twisted ratio by
\begin{equation}\label{eq:aligned-ratio}
  \frac{Z_{a m, M}(\pi/2)}{Z_{a m, M}(0)} \le \exp\!\left(-\frac{\rho}{10^{174}}\right).
\end{equation}
To cover \emph{every} sufficiently large even physical width \(L\) (not just multiples of the terminal block scale), we compare even powers of the horizontal transfer matrix at two nearby widths via traces at both lengths without assuming eigenvalue positivity: choosing the stage \(k\) from \(L\) so that \(2 \ee^{32\rho} \le k \ee^{-\rho / 10^{174}}\) keeps the relative width-rounding remainder at most \(1/(2k)\), degrading the exponent only from \(10^{-174}\) to \(10^{-175}\) and proving Proposition~\ref{prop:rect-work} for all even \(L \ge L_0(\rho)\) and all integer heights \(M\) (odd or even) with \(M \le L \le 2 M\).

\paragraph{Half-angle cosine mixtures and proof of Theorem~\ref{thm:low-bkt}.}
To convert the quarter-turn bound \(W_{L, M}\) at \(t = \pi/2\) into a bound on the curvature \(U_N\) at \(t = 0\) for both even and odd periods, fold the torus across a single seam into a two-leg basis where mirror-fixed sites stay single and paired sites use the mixed real/circular basis. After an angle-independent scalar shift, each step preserves the cone of admissible contractions, and closing the trace yields a polynomial in \(\cos(t/2)\) with nonnegative coefficients. Termwise Young comparison on this nonnegative cosine mixture passes to the continuous-time limit and yields, for every rectangle \(L \times M\) (arbitrary parities) and every \(t \in \R\) with \(\cos(t/2) \ge 1/2\) (Figure~\ref{fig:mechanism}(b)),
\begin{equation}\label{eq:half-angle-exp}
  \frac{Z_{L, M}(t)}{Z_{L, M}(0)}
  \le \exp\!\Bigl(-2\bigl(1 - \cos(t/2)\bigr)\, W_{L, M}\Bigr).
\end{equation}
Comparing second derivatives at \(t = 0\) immediately gives \(U_{L, M} \ge W_{L, M}/2\). Applying a single double cover in the horizontal direction alongside \(Z_{2L, M}(0) / Z_{L, M}(0)^2 \ge \ee^{-2 W_{L, M}} \ge \ee^{-4 U_{L, M}}\) gives the second inequality for every square torus \(\Lambda_N\) (odd or even):
\begin{equation}\label{eq:work-to-U}
  U_N \ge \frac{W_{N, N}}{2},
  \qquad
  U_N \ge \ee^{-4 U_N} W_{2N, N}.
\end{equation}

Now fix \(b \ge 2^{3502}\), so \(\rho = b/4 \ge 2^{3500}\), and set \(d := 1/(4 \times 10^{175}) = 2 c_0\). By Proposition~\ref{prop:rect-work}, both \(W_{2k + 4, 2k + 4} \ge d b\) and \(W_{2N, N} \ge d b\) hold for all sufficiently large \(k\) and all sufficiently large \(N\) (since \(2N\) is always even and \(N \le 2N \le 2N\)). The bound \(W_{2k + 4, 2k + 4} \ge 2 c_0 b\) yields~\eqref{eq:quant-quarter} directly, and via the first inequality in~\eqref{eq:work-to-U} separately implies \(U_{2k + 4}^{(i)} \ge c_0 b\) eventually, which rules out \(U_N \to 0\), forces \(\mu(b) = 0\), and gives \(\liminf_{k \to \infty} (\Upsilon_{2k + 4}^{(i)}/J) \ge c_0\). The strict bound \(\Upsilon_{\mathrm{tr}}(b)/J > c_0\) then follows immediately from the strict separation~\eqref{eq:strict-sep} proved in Section~\ref{sec:stiffness}. From the second inequality in~\eqref{eq:work-to-U}, \(U_N^{(i)} \ge d b\, \ee^{-4 U_N^{(i)}}\) holds for all sufficiently large \(N\) of \emph{either} parity. Since \(b \ge 2^{3502}\) satisfies \(d^6 b \ge 1\) and \(\log b \ge 840\), taking logarithms and applying \(\log u = \log(u/8) + \log 8 \le (u/8 - 1) + 7 = u/8 + 6\) yields
\begin{equation}\label{eq:log-all-period}
  4 U_N^{(i)} + \frac{U_N^{(i)}}{8} + 6
  \ge 4 U_N^{(i)} + \log U_N^{(i)}
  \ge \log(d b)
  \ge \frac{5}{6}\log b,
\end{equation}
whence \(U_N^{(i)} \ge (\log b)/5\) for all sufficiently large \(N\) (odd and even alike), proving~\eqref{eq:quant-stiff}.

Finally, let \(E := \{b > 0 : \mu(b) > 0\}\). By Theorem~\ref{thm:plane-mass} and Theorem~\ref{thm:dichotomy}, \(E\) is open in \(\R\), contains \((0, 897/2500]\), and is bounded above by \(2^{3502}\). Setting
\begin{equation}\label{eq:uv-def}
  u := \sup\bigl\{t > 0 : (0, t) \subseteq E\bigr\},
  \qquad
  v := \sup E,
\end{equation}
gives \(897/2500 < u \le v \le 2^{3502}\); openness of \(E\) excludes both \(u\) and \(v\) from \(E\), so \(\mu(u) = 0\) and \(\mu(b) = 0\) for all \(b \ge v\), while the definition of \(v = \sup E\) supplies a point \(b \in E \cap (s, v)\) for every \(s < v\). This proves Theorem~\ref{thm:low-bkt}.

\section{Two Static Stiffnesses and Strict Separation}\label{sec:stiffness}

In this section we prove Theorem~\ref{thm:stiffness}. Throughout, fix \(b > 0\) and set \(c := b/2\).

\subsection{Finite-time currents and the minimum-mode gap}\label{subsec:stiff-gap}

\paragraph{Finite-time dimer current representation.}
On an \(L \times P\) periodic rectangle, discretize imaginary time into \(k\) slices, permitting at each slice only matchings of vertex-disjoint directed nearest-neighbor hops. At fixed finite volume and arbitrary complex edge weights, the product of slice matrices converges to the matrix exponential \(\ee^{\mathcal{A}}\) as \(k \to \infty\). Each discrete history assigns a net signed integer current \(J_e \in \Z\) to every positively oriented bond \(e\), and combining spatial reflection with particle-hole inversion renders the signed-current correlation matrices symmetric with controlled signs. By real-tilt exponential moment bounds, the fourth moments of any linear functional \(\sum_e f(e) J_e\) remain uniformly bounded as \(k \to \infty\), so the second moment converges to the exact Peierls curvature \(K_N(b, f)\) in~\eqref{eq:model-K}.

By discrete current conservation on every closed history, the sum of vertical bond currents across any horizontal cut equals the same integer winding number \(W_2 \in \Z\), whose variance in the \(k \to \infty\) limit equals \(U_N^{(2)}\)~\cite{pollock1987,harada1997}. Writing \(\E_{N, k}\) for the finite-clock sum normalized by the exact partition function \(Z_N(0)\) (whose total mass converges to \(1\) as \(k \to \infty\), so normalizing by the finite-clock partition sum yields the same limit), weighting column \(x \in \Z/N\Z\) by \(\cos(q x)/N\) and \(\sin(q x)/N\) gives the static transverse response
\begin{equation}\label{eq:stiff-F-curr}
  F_N(b, q)
  = \lim_{k \to \infty} \E_{N, k}\!\left[
      \left(\frac{1}{N}\sum_{x = 0}^{N - 1} \cos(q x)\, I_x\right)^2
      + \left(\frac{1}{N}\sum_{x = 0}^{N - 1} \sin(q x)\, I_x\right)^2
    \right],
\end{equation}
where \(I_x := \sum_{y = 0}^{N - 1} J_{((x, y), 2)}\) is the total signed vertical current in column \(x\). Note also that for any rectangle \(L \times P\) of arbitrary parities, iterating the double-cover ratio bound gives the cylinder normalization
\begin{equation}\label{eq:cyl-norm}
  1 \le \frac{Z_{L, P}(0)}{r_P^L} \le \exp\!\left(c \Bigl(\frac{\pi}{2}\Bigr)^2 \frac{P}{L}\right),
\end{equation}
where \(r_P > 0\) is the bulk per-column partition factor at vertical period \(P\).

\paragraph{Staircase profile and three-band winding quantization.}
Assume now that \(\mu(b) = 0\), and fix an even torus side \(N = 2 h + 4\) together with the fundamental nonzero mode \(q_1 = 2\pi / N\). By Theorem~\ref{thm:dichotomy}(2), the even-period bound gives \(U_N^{(i)} \ge d_N^{(i)} > 897/5000 > 1/10\). Replace the smooth phase \(q_1 x\) by the piecewise-constant staircase \(\tilde{\phi}(x) := q_1 \cdot 2\lfloor x/2 \rfloor\), which takes the same value on each adjacent column pair \((2m, 2m + 1)\). Because distinct column pairs carry nonpositive cross-covariances of their vertical currents, the staircase excess over the uniform twist variance \(U_N\) can be bounded below by correlations between separated macroscopic bands.

To evaluate the cost of passing from the staircase profile back to the Fourier wave \(q_1 x\), Young's inequality on the cosine and sine curvatures together with \((\cos \tilde{\phi}(x) - \cos(q_1 x))^2 + (\sin \tilde{\phi}(x) - \sin(q_1 x))^2 \le q_1^2\) yields, for every \(q > 0\),
\begin{equation}\label{eq:stair-cost}
  F_N^{\mathrm{stair}}(b, q) \le F_N(b, q) + c(2 q + q^2).
\end{equation}
To lower-bound \(F_N^{\mathrm{stair}}(b, q_1) - U_N\), choose a dyadic scale \(r = 2^j \ge \max(8, c, 15360(2\pi)^2 \ee)\) and set \(m := 3 j\), so \(2^m = r^3 \ge 8\). Define the cylinder prefactor and recursive sequence
\begin{equation}\label{eq:gap-params}
  B := (c + 2)\exp\!\Bigl(2 c \bigl(\tfrac{\pi}{2}\bigr)^2 r^3\Bigr),
  \qquad
  s := \frac{2\pi}{80 r^3},
  \qquad
  a_0 := \frac{s^2}{B},
  \qquad
  a_{t + 1} := \frac{a_t^2}{B}.
\end{equation}
For any column subset \(A \subseteq \Z/N\Z\), define the normalized band current \(B_A := N^{-1}\sum_{x \in A} I_x\), so that \(B_{\Z/N\Z} = W_2 \in \Z\). For any even \(N \ge 24 \cdot 2^m\), choose an even band width \(\ell \ge 2\) satisfying \(3 \cdot 2^m \ell \le N \le 4 \cdot 2^m \ell\), and partition \(\Z/N\Z\) into three consecutive bands of width \(\ell\) (carrying combined normalized current \(B_{3\ell}\) and middle-band current \(B_{\mathrm{mid}}\)) together with the complementary arc of width \(N - 3\ell\) (carrying normalized current \(B_{\mathrm{comp}}\)). Integer quantization \(W_2 = B_{3\ell} + B_{\mathrm{comp}} \in \Z\) together with \(U_N > 1/10\) produces (for sufficiently fine clock resolution \(k\)) the strictly positive lower bound \(s\) on the bounded sine-weighted correlation \(\E_{N, k}[B_{\mathrm{mid}}(-\sin(2\pi B_{\mathrm{comp}}))] = \E_{N, k}[B_{\mathrm{mid}} \sin(2\pi B_{3\ell})]\), which gives initial normalized trace correlation at least \(a_0\). Applying \(m\) steps of reflection-positivity Schwarz doubling propagates this correlation across equal gaps \(g = 2^m \ell\) (reaching \(a_m\)), and a final shift step sets one gap to \(d = N/2 - \ell - g\) (\(0 \le d \le g\)), covering every even side \(N \ge 24 \cdot 2^m\) without arithmetic divisibility restrictions and yielding
\begin{equation}\label{eq:stair-excess}
  F_N^{\mathrm{stair}}(b, q_1) - U_N \ge \frac{a_m^2}{B^2} =: 2\epsilon_b > 0.
\end{equation}
Since \(c(2 q_1 + q_1^2) \to 0\) as \(N \to \infty\), combining~\eqref{eq:stair-cost} and~\eqref{eq:stair-excess} proves that
\begin{equation}\label{eq:min-mode-gap}
  F_N(b, 2\pi/N) \ge U_N^{(i)} + \epsilon_b
\end{equation}
for all sufficiently large even \(N\), establishing~\eqref{eq:fund-gap} before taking any thermodynamic limit of current correlations.

\subsection{Ordered thermodynamic limit at nonzero momentum}\label{subsec:stiff-ordered}

Let \(\gamma_N(x, y)\) denote the finite-volume thermal covariance (in the \(k \to \infty\) limit) of the vertical bond currents at \((0, 0)\) and \((x, y) \in \Lambda_N\), and let \(M_N(x) := \sum_{y = 0}^{N - 1} \gamma_N(x, y)\) be its longitudinal column sum. For any allowed wave number \(q\) on \(\Lambda_N\), translation and reflection symmetry rewrite~\eqref{eq:stiff-F-curr} as the cosine series
\begin{equation}\label{eq:F-cos-series}
  F_N(b, q) = \sum_{x = 0}^{N - 1} \cos(q x)\, M_N(x).
\end{equation}
To prove sequence-independent convergence of \(F_{N_j}(b, q_j)\) at fixed \(q \in (0, \pi)\) without assuming joint \(\ell^1\) summability in \((x, y)\), we establish three successive estimates valid at \emph{every} fixed \(b > 0\):

\begin{enumerate}
  \item \emph{Replica clustering and local current covariance limits.}
  Consider two disjoint local bond-phase deformations \(\varphi, \psi\) on \(\Lambda_N\) measured from a common center \(z\) (counting both endpoints of every affected bond, with \(\varphi\) inside radius \(a\) and \(\psi\) beyond radius \(k > a\), and total support size at most \(8\) bonds for the uniform prefactor, or a support-dependent prefactor in general). Doubling the torus into two replicas and pairing each deformed bond with a parallel bond carrying rotated sum/difference coordinates reduces the connected phase characteristic function \(\abs{\chi_N(\varphi + \psi) - \chi_N(\varphi)\chi_N(\psi)}\) to the weight of configurations carrying an odd inter-replica current across the support of \(\varphi\). Applying a real diagonal similarity transform with a logarithmic plateau potential of controlled Dirichlet energy yields an explicit algebraic clustering bound proportional to \(k^{-2 \eta_b}\). Embedding the square estimate into rectangles (\(2k \le L \le P\)) via strip reflection-positivity Schwarz comparisons makes two-bond characteristic-function differences summable along dyadic size increases, and uniform fourth moments (\(\le 96 \ee^c\) per bond for sufficiently fine clocks) pass this to convergence of every fixed-displacement covariance:
  \begin{equation}\label{eq:gamma-lim}
    \lim_{N \to \infty} \gamma_N(x, y) = \gamma_\infty(x, y)
    \qquad \text{for every } (x, y) \in \Nat^2.
  \end{equation}

  \item \emph{Longitudinal marginal convergence via a \(-3/2\) envelope.}
  Holding the transverse separation \(x \in \Nat\) fixed, sampling \(m^2\) alternating vertical positions across two spans of length \(2 m^2\) starting at \(0\) and \(4 m^2\) on cylinders with \(8 m^2 \le L\) and \(m^2 \le P\) bounds the summed current-product expectation by \(C_c m P\). In the vertical transfer representation, convexity of the squared same-offset transfer-window norm combined with Schwarz for mixed insertions (splitting complementary vertical lengths into floor and ceiling halves) yields a uniform decay envelope
  \begin{equation}\label{eq:long-decay}
    \abs{\gamma_N(x, y)} \le C_c' \bigl(y^{-3/2} + (N - y)^{-3/2}\bigr)
    \qquad (6 \le y \le N - 6),
  \end{equation}
  whose tails are summable uniformly in \(N\). Together with~\eqref{eq:gamma-lim}, this proves that the longitudinal column sum converges for every fixed transverse offset \(x \in \Nat\):
  \begin{equation}\label{eq:marg-lim}
    \lim_{N \to \infty} M_N(x) = M_\infty(x).
  \end{equation}

  \item \emph{Oscillatory transverse tail cancellation.}
  Write the horizontal (transverse) transfer matrix of the finite-time dimer representation in its real symmetric eigenbasis with eigenvalues \(\{\lambda_\alpha\}\) (which may have either sign). Because each column-current insertion is real skew-symmetric, for any displacement \(1 \le x \le N - 1\) the unnormalized covariance is a weighted sum over eigenvalue pairs \((\lambda, \sigma)\) with \emph{nonnegative} weights \(w_{\lambda, \sigma} \ge 0\) multiplying \(-\lambda^{x - 1} \sigma^{N - 1 - x}\); the zero pair \((\lambda, \sigma) = (0, 0)\) contributes nothing and is discarded. For any \(q \in (0, \pi)\) and every nonzero pair \((\lambda, \sigma) \ne (0, 0)\), multiplying the finite oscillatory sum over \(d \le x \le N - d\) by the strictly positive denominator
  \begin{equation}\label{eq:osc-denom}
    \lambda^2 + \sigma^2 - 2\lambda\sigma\cos q
    \ge (1 - \abs{\cos q})(\lambda^2 + \sigma^2)
  \end{equation}
  telescopes all interior terms identically and leaves only the two boundary terms at \(x = d\) and \(x = N - d\). Choosing an odd cutoff \(d = 2l + 1\) (with \(l \ge 1\) and \(2(2l + 1) \le N\)), controlling the endpoint weights via convexity, Schwarz (reducing any odd complementary exponent on odd tori to neighboring even exponents), and~\eqref{eq:cyl-norm} bounds the truncated tail of~\eqref{eq:F-cos-series} for every allowed wave number \(q \in (0, \pi)\) on \(\Lambda_N\) by
  \begin{equation}\label{eq:tail-est}
    \left\lvert
      F_N(b, q) - M_N(0) - 2 \sum_{x = 1}^{2l} \cos(q x)\, M_N(x)
    \right\rvert
    \le \frac{4(c + 1)\exp\!\bigl(2 c (\pi/2)^2\bigr)}{(l + 1)(1 - \abs{\cos q})}.
  \end{equation}
\end{enumerate}

For any fixed \(q \in (0, \pi)\) and any sequences \(N_j \to \infty\) and eventually allowed \(q_j \to q\), the denominator \(1 - \abs{\cos q_j}\) stays bounded below by \((1 - \abs{\cos q})/2 > 0\) eventually. Taking \(l\) large makes the right-hand side of~\eqref{eq:tail-est} arbitrarily small uniformly for all sufficiently large \(j\) (with \(N_j \ge 2(2l + 1)\)), while the finite partial sum over \(0 \le x \le 2l\) converges by~\eqref{eq:marg-lim} to \(M_\infty(0) + 2 \sum_{x = 1}^{2l} \cos(q x) M_\infty(x)\). Thus \(F_{N_j}(b, q_j)\) converges to a common limit \(F_\infty(b, q)\) independent of the approximating sequence, proving~\eqref{eq:ordered-F}.

\subsection{Strict separation in the algebraic phase}\label{subsec:stiff-sep}

In the same real eigenbasis of the horizontal transfer matrix, evaluating the full sum over \(1 \le x \le N - 1\) for allowed wave numbers \(0 < q \le r < \pi\) on an \emph{even} torus \(N\) gives, for every eigenvalue pair \((\lambda, \sigma)\),
\begin{equation}\label{eq:even-mono-id}
  (\lambda^2 + \sigma^2)(\lambda^N + \sigma^N)
  - 2 \lambda \sigma (\lambda \sigma^{N - 1} + \sigma \lambda^{N - 1})
  = (\lambda^2 - \sigma^2)(\lambda^N - \sigma^N) \ge 0,
\end{equation}
because \(N\) is even and \(t \mapsto t^{N/2}\) is increasing on \([0, \infty)\). Because the interior weights carry an overall minus sign in~\eqref{eq:F-cos-series} and \(\cos r \le \cos q\), multiplying by the positive denominators~\eqref{eq:osc-denom} proves that \(q \mapsto F_N(b, q)\) is \emph{monotonically nondecreasing} on allowed wave numbers in \((0, \pi)\) for every even \(N \ge 4\).

Passing this monotonicity to the thermodynamic limit~\eqref{eq:ordered-F} along even periods shows that \(F_\infty(b, \cdot)\) is nondecreasing on \((0, \pi)\). Since \(0 \le F_\infty(b, q) \le b/2\) by~\eqref{eq:F-basic}, the right limit
\begin{equation}\label{eq:T-inf}
  T(b) = \lim_{q \downarrow 0} F_\infty(b, q) = \inf_{q \in (0, \pi)} F_\infty(b, q) \in \bigl[0, b/2\bigr]
\end{equation}
exists at every \(b > 0\), completing Theorem~\ref{thm:stiffness}(1).

Now assume \(\mu(b) = 0\). Fix any \(q \in (0, \pi)\) and consider the allowed wave numbers \(q_{2k + 4}^* \to q\) along even periods \(N = 2k + 4\). Because \(2\pi / N \to 0 < q\), we eventually have \(2\pi / N \le q_N^* < \pi\), so even-period monotonicity combined with~\eqref{eq:min-mode-gap} gives
\begin{equation}\label{eq:sep-step}
  U_N^{(i)} + \epsilon_b \le F_N(b, 2\pi / N) \le F_N(b, q_N^*)
\end{equation}
for all sufficiently large even \(N\). Taking \(\limsup_{k \to \infty}\) on both sides yields \(\limsup_{k \to \infty} U_{2k + 4}^{(i)} + \epsilon_b \le F_\infty(b, q)\) for every \(q \in (0, \pi)\); taking the infimum over \(q \in (0, \pi)\) via~\eqref{eq:T-inf} proves
\begin{equation}\label{eq:sep-final}
  \limsup_{k \to \infty} U_{2k + 4}^{(i)} + \epsilon_b \le T(b),
\end{equation}
and since \(U_{2k + 4}^{(i)} > 91/1000 > 0\) uniformly, we obtain~\eqref{eq:strict-sep} and Theorem~\ref{thm:stiffness}(2). Notice that the tail estimate~\eqref{eq:tail-est} is never required to be uniform as \(q \downarrow 0\): it is applied only at each fixed interior \(q \in (0, \pi)\), after which monotonicity transfers the uniform finite-volume gap~\eqref{eq:min-mode-gap} directly to the infimum \(T(b)\).

\subsection{Quadratic suppression in the massive phase}\label{subsec:stiff-massive}

Suppose finally that \(\mu(b) > 0\). For two vertical bonds \(e_0 = ((0, 0), 2)\) and \(e = ((x, y), 2)\) lying in \emph{distinct} columns (\(\rad(x) > 0\)), their endpoint sets are disjoint, so the mixed second derivative of the Peierls partition function has no contact term. By holomorphy of the finite-dimensional matrix exponential, rotating the Peierls tilt parameter from imaginary (\(\ii t\)) to real (\(t\)) flips the sign of the mixed second derivative, expressing \(\gamma_N(x, y)\) directly in terms of the two Duhamel time-ordered current four-point traces.

Every pair of endpoints between \(e_0\) and \(e\) is separated in \(\ell^\infty\) distance by at least \(\max(\rad(x), \rad(y) - 1)\). Choosing any decay rate \(0 < r < \mu(b)\), the exponential two-point bound~\eqref{eq:short-bounds} combined with the two-current time-ordered correlation inequality of~\cite{misaki2026bkt} yields constants \(A_{b, r} > 0\) and \(r > 0\) independent of \(N\) such that
\begin{equation}\label{eq:curr-exp}
  \abs{\gamma_N(x, y)} \le A_{b, r} \exp\!\bigl(-r(\rad(x) + \rad(y))\bigr)
  \qquad (\rad(x) > 0).
\end{equation}
Summing~\eqref{eq:curr-exp} over \(y \in \Z/N\Z\) gives \(\abs{M_N(x)} \le A_{b, r}' \ee^{-r \rad(x)}\) for all \(x\) with \(\rad(x) > 0\). In the difference \(F_N(b, q) - F_N(b, 0) = \sum_{x = 0}^{N - 1} (\cos(q x) - 1) M_N(x)\), the singular column \(x = 0\) cancels identically, and for every allowed wave number \(q\) on \(\Lambda_N\) periodicity gives \(\cos(q x) = \cos(q\, \rad(x))\), whence \(\abs{\cos(q x) - 1} \le q^2 \rad(x)^2\). Summing the weighted geometric series \(\sum_{x \ne 0} \rad(x)^2 \ee^{-r \rad(x)}\) uniformly over all \(N \ge 4\) produces a constant \(C_b > 0\) such that
\begin{equation}\label{eq:massive-quad-proof}
  \abs{F_N(b, q) - F_N(b, 0)} \le C_b q^2
\end{equation}
for every \(N \ge 4\) and every allowed \(q\) on \(\Lambda_N\), proving~\eqref{eq:massive-quad}.

Because \(0 \le F_N(b, q) \le F_N(b, 0) + C_b q^2 = U_N^{(1)} + C_b q^2\) and \(U_N^{(1)} \to 0\) when \(\mu(b) > 0\), every joint sequence \(N_j \to \infty\) and eventually allowed \(q_j \to 0\) satisfies \(F_{N_j}(b, q_j) \to 0\). Likewise, for each fixed \(q \in (0, \pi)\), taking \(N \to \infty\) along the allowed approximants \(q_N^* \to q\) gives \(0 \le F_\infty(b, q) \le C_b q^2\), whence \(T(b) = \lim_{q \downarrow 0} F_\infty(b, q) = 0\). Together with \(T(b) > 0\) whenever \(\mu(b) = 0\) from~\eqref{eq:strict-sep} and the dichotomy of Theorem~\ref{thm:dichotomy}, this yields \(T(b) = 0 \iff \mu(b) > 0\) and \(T(b) > 0 \iff \mu(b) = 0\), completing Theorem~\ref{thm:stiffness}.

\section{Discussion and Open Problems}\label{sec:discussion}

\subsection{Physical origin of stiffness separation}\label{subsec:disc-physics}

A central lesson of Theorems~\ref{thm:low-bkt} and~\ref{thm:stiffness} is that the two standard microscopic probes of two-dimensional superfluid rigidity behave differently across the entire BKT phase, even though both are obtained from negative second derivatives of the logarithm of the equilibrium partition function with respect to static Peierls vector potentials (summing the cosine and sine curvatures in the modulated case before taking ordered limits). In the massive high-temperature phase (\(\mu(b) > 0\)), finite correlation length suppresses off-column current correlations exponentially, making \(F_N(b, q)\) uniformly \(O(q^2)\)-close to \(U_N = F_N(b, 0)\) across all volumes \(N \ge 4\) and allowed lattice momenta (\(N q \in 2\pi\Z\)), and guaranteeing that the two limits \(N \to \infty\) and \(q \to 0\) commute along eventually allowed sequences (both vanish).

In the low-temperature BKT phase (\(\mu(b) = 0\)), by contrast, algebraically correlated fluctuations destroy uniform \(O(q^2)\) continuity at \(q = 0\). At the microscopic level, worldline winding \(W_2 \in \Z\) contributes positively to \(U_N = \E[W_2^2]\), and Theorem~\ref{thm:stiffness}(2) establishes the strict inequality \(\limsup_{N\text{ even}} U_N < T(b)\) unconditionally throughout the \emph{entire} zero-mass phase \(\mu(b) = 0\) by directly comparing modulated and uniform current-fluctuation covariances in the spin-\(1/2\) lattice Hamiltonian, without assuming a hydrodynamic free-energy functional, Gaussian spin-wave renormalization, or identification with a dynamical superfluid weight. This microscopic separation between two static limits complements earlier continuum and numerical analyses distinguishing equilibrium twist response from dynamical phase rigidity~\cite{ps2000} and predicting a persistent square-torus winding correction relative to bulk phase rigidity~\cite{melko2004}.

At the methodological level, overcoming the \(S = 1/2\) quantum barrier required replacing the large-spin / high-occupation semiclassical short-time slab analysis of~\cite{misaki2026bkt} with a genuinely non-semiclassical low-temperature scheme. Because a single spin-\(1/2\) site admits no controlled large-spin parameter, the coherent planar order parameter emerges only after coarse-graining onto mesoscopic \(a \times a\) blocks (\(a \asymp b\), with \(10^8 a \le b/4 < 2 \cdot 10^8 a\)) via balanced single-slice Pauli measurements, where trace tangent inequalities and weak two-outcome measurements exponentially suppress simultaneous small-amplitude events without breaking \(U(1)\) symmetry or invoking an infinite-volume state. Once the block angle field is defined modulo \(4\) with reflection-equivariant tie breaking, multiscale integer charge cancellation closes purely in terms of finite-volume transfer strips and odd-observable constant-error elimination.

\subsection{Connections to cold-atom and magnetic experiments}\label{subsec:disc-exp}

By the Matsubara--Matsuda mapping~\cite{mm1956}, the spin-\(1/2\) quantum XY Hamiltonian~\eqref{eq:intro-H} is unitarily equivalent to hard-core lattice bosons at mean half filling (\(\langle n_x \rangle = 1/2\)) with nearest-neighbor hopping \(t_{\mathrm{hop}} = J/2\) and infinite on-site repulsion \(U_{\mathrm{int}} = \infty\). Optical-lattice hard-core boson experiments near half filling directly realize this square-lattice Hamiltonian and have recently measured finite-temperature spin diffusion~\cite{fitzner2026}. In continuum two-dimensional ultracold Bose gases~\cite{hadzibabic2006,bloch2008,desbuquois2012,christodoulou2021}, matter-wave interferometry, critical-velocity tests, and first- and second-sound measurements probe BKT coherence and superfluidity, while spatially modulated artificial gauge fields have been proposed to measure the transverse momentum-dependent response directly~\cite{carusottoCastin2011}. In solid-state quantum magnetism, layered easy-plane spin-\(1/2\) ferromagnets such as \(\mathrm{K}_2\mathrm{CuF}_4\) serve as experimental analogs of~\eqref{eq:intro-H} up to weak residual exchange anisotropy and interlayer coupling, where neutron scattering has probed KT-like correlations across the transition~\cite{hirakawa1982}. Theorem~\ref{thm:stiffness} proves that on periodic square tori the even-period uniform winding variance \(\limsup_{N\text{ even}} U_N\) and the ordered transverse response \(T(b)\) differ by a strictly positive margin throughout the entire algebraic phase; this directly underscores the importance of aspect-ratio and momentum-extrapolation protocols in path-integral Monte Carlo simulations~\cite{pollock1987,harada1997,harada1998,ceccarelli2013,melko2004} and motivates analogous geometry-sensitive analyses in mesoscopic ring and box experiments.

\subsection{Open problems}\label{subsec:disc-open}

Several fundamental mathematical questions remain open for the two-dimensional spin-\(1/2\) quantum XY model:
\begin{enumerate}
  \item \emph{Uniqueness of the critical temperature and temperature monotonicity.} Theorem~\ref{thm:low-bkt}(3) establishes finite transition endpoints \(897/2500 < u \le v \le 2^{3502}\) without assuming monotonicity of \(\mu(b)\) in \(b\). Proving that \(u = v\) (a single sharp transition temperature, as proved for the classical planar XY model~\cite{vel2023}) and ruling out re-entry inside \((u, v)\) remain open; moreover, our conservative threshold \(2^{3502}\) lies far above Monte Carlo estimates for the convention~\eqref{eq:intro-H}, namely \(T_c/J = 0.3427(2)\) (\(b_c \approx 2.918\)~\cite{harada1997,harada1998}) and \(T_c/J = 0.34385(9)\) (\(b_c \approx 2.908\)~\cite{ceccarelli2013}; see also~\cite{melko2004}).
  \item \emph{Convergence of \(U_N\) and the universal Nelson--Kosterlitz jump.} In the algebraic phase \(\mu(b) = 0\), we prove \(0 < \liminf_{N\text{ even}} U_N \le \limsup_{N\text{ even}} U_N < T(b)\), but neither existence of \(\lim_{N \to \infty} U_N\) nor the exact critical jump is established. In particular, effective phase-winding theory predicts a slight thermodynamic-limit reduction of the square-torus winding stiffness relative to the bulk Nelson--Kosterlitz jump \(2/\pi \simeq 0.636620\) (\(\rho_s^W / \rho_s \simeq 0.9998247\), \(\beta_c \rho_s^W \simeq 0.636508\))~\cite{nk1977,ps2000,melko2004,ceccarelli2013}; whether \(T(b)\) coincides with this effective bulk stiffness remains open.
  \item \emph{Sharp critical exponents and all-period linear low-temperature stiffness.} Theorem~\ref{thm:dichotomy}(2) bounds \(G(z)\) between \(c_b (1 + D(z))^{-1}\) and \((1 + D(z))^{-\eta_b}\) with different exponents on the two sides; proving exact power-law asymptotics with the critical exponent \(\eta = 1/4\)~\cite{kosterlitz1974} remains open. Likewise, extending the linear-in-\(b\) bound \(\liminf_{N} U_N/b \ge c_0\) from even periods to odd periods (where Theorem~\ref{thm:low-bkt}(2) currently gives \(\liminf_N U_N \ge (\log b)/5\)) is open.
  \item \emph{Canonical fixed-filling ensembles and dynamical superfluid weight.} All results here hold in the full \(2^{N^2}\)-state Gibbs trace (where \(\langle n_x \rangle = 1/2\) automatically). Extending the BKT transition and stiffness separation to fixed-particle-number canonical sectors (away from or at half filling) and relating the static limits \(U_N\) and \(T(b)\) to real-time dynamical conductivity and Drude weights~\cite{swz1993,ps2000,majumderGarg2016} remain important directions for future work.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All twelve public theorems underlying Proposition~\ref{prop:micro-thermal} and Theorems~\ref{thm:plane-mass}--\ref{thm:stiffness} have been formally proved from first principles in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 Lake package \code{spin-half-bkt-lean} (revision \code{88b16d9}, publicly available at \url{https://github.com/takkyu2/spin-half-bkt-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667897}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point simulation, random sampling, or external solver verdict enters any proof. All twelve comparison targets depend exclusively on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Specification isolation and theorem concordance}\label{subsec:app-concordance}

The standalone package contains 600 tracked files totaling 2,146,921 bytes (2.05~MiB), including 574 Lean source files (52,813 physical lines): \code{Challenge.lean}, \code{Solution.lean}, \code{Axioms.lean}, \code{scripts/Interface.lean}, 137 modules in \code{QXY/} (adapted from the companion Apache-2.0 library \code{quantum-bkt-lean}~\cite{misaki2026bkt} for all-spin finite-volume and mass-criterion infrastructure, omitting all large-spin and Bose--Hubbard components), and 433 new spin-\(1/2\) modules in \code{Half/}. Every Lean source file begins with \code{module} and lies far below the 10,000-line per-file limit.

The independent specification \code{Challenge.lean} (282 physical lines, 14,212 bytes) imports only 7 pinned \code{Mathlib.*} submodules, defines the microscopic model and observables in namespaces \code{QXY}, \code{Half}, and \code{Half.Spec}, and states the twelve targets via twelve \code{private axiom Goal.*} declarations passed directly to matching public theorems. The proof entry point \code{Solution.lean} (66 lines) never imports \code{Challenge.lean}, draws an identical independent copy of the model definitions from \code{Half/Definitions.lean}, proves all twelve targets with zero \code{sorry} placeholders, and contains none of the \code{Goal.*} declarations. Table~\ref{tab:concordance} maps all twelve targets in \code{comparator.json} order to the numbered results in Section~\ref{sec:model}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the twelve comparison targets in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{Half}, in \code{comparator.json} order) and the results of this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{4.0cm}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Half.*}) & Paper result & Statement summary \\
\midrule
1 & \code{microscopic} & Prop.~\ref{prop:micro-thermal}(1) & Spin-\(1/2\) / hard-core algebra, \(H_N(J)\) identity, \(\langle n_x\rangle = 1/2\), scaling in \(b = \beta J\) \\
2 & \code{thermal_response} & Prop.~\ref{prop:micro-thermal}(2) & Hermiticity, trace positivity, \code{HasDerivAt} curvatures, \(0 < d_N \le U_N \le b/2\), \(F_N(0) = U_N\), \(0 \le F_N(q) \le b/2\) \\
3 & \code{mass_criterion} & Thm.~\ref{thm:plane-mass} (preamble, (2)) & Unique \(\alpha \in (7/40, 9/50)\), openness of \(\{\mu > 0\}\), \(\mu(b) = \lim_k(-k^{-1}\log G(k,0))\), finite-box criterion and even rates \\
4 & \code{plane_power_law} & Thm.~\ref{thm:plane-mass}(1) & All-period plane limit \(G(z)\), strict positivity, \((1+D)^{-\eta_b}\) upper bounds, vanishing condensate density \\
5 & \code{phase_dichotomy} & Thm.~\ref{thm:dichotomy} & Exclusive and exhaustive partition into \code{Short b} (\(\mu > 0\)) and \code{Algebraic b} (\(\mu = 0\)) \\
6 & \code{high_temperature} & Thm.~\ref{thm:dichotomy} & Exponential phase \code{Short b} for every \(0 < b \le 897/2500\) \\
7 & \code{cold_ray} & Thm.~\ref{thm:low-bkt}(1) & Algebraic BKT phase \code{Algebraic b} for every \(b \ge 2^{3502}\) \\
8 & \code{bkt_endpoints} & Thm.~\ref{thm:low-bkt}(3) & Finite endpoints \(897/2500 < u \le v \le 2^{3502}\) without monotonicity \\
9 & \code{ordered_response} & Thm.~\ref{thm:stiffness}(1) & Sequence-independent limit \(F_\infty(b, q)\), monotonicity on \((0,\pi)\), existence of \(T(b) \in [0, b/2]\) \\
10 & \code{stiffness_gap} & Thm.~\ref{thm:stiffness}(2) & Strict separation \(\limsup_{k} U_{2k+4} < T(b)\) and fundamental-mode gap throughout \(\mu(b) = 0\) \\
11 & \code{quantitative_stiffness} & Thm.~\ref{thm:low-bkt}(2) & For \(b \ge 2^{3502}\): \(\liminf U_{2k+4}/b \ge c_0\), \(T(b)/b > c_0\), all-period \(\liminf U_N \ge (\log b)/5\), quarter-twist decay \\
12 & \code{massive_response} & Thm.~\ref{thm:stiffness}(3) & \(T(b) = 0 \iff \mu(b) > 0\); under \(\mu(b) > 0\), uniform \(\abs{F_N(q) - U_N} \le C_b q^2\) on allowed \(q\) and vanishing eventually allowed joint limits \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Section-by-section Lean module map}\label{subsec:app-modules}

To keep Sections~\ref{sec:intro}--\ref{sec:discussion} free of implementation identifiers, Tables~\ref{tab:module-map-a} and~\ref{tab:module-map-b} map the principal definitions, observables, and proof stages in the main text to the underlying Lean declarations and modules in \code{spin-half-bkt-lean}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section Lean module map (Part~I: Sections~\ref{sec:model}--\ref{sec:lowtemp}, covering model definitions, the full-plane limit, and the low-temperature quarter-turn proof).}
\label{tab:module-map-a}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and declarations \\
\midrule
\S\ref{sec:model} & Lattice, spin-\(1/2\) operators, twists, Peierls response, predicates & \code{Challenge.lean} and \code{Half/Definitions.lean}: \code{QXY} model and mass definitions (\code{side}, \code{Site}, \code{Bond}, \code{Arc}, \code{State}, \code{raise}, \code{lower}, \code{hop}, \code{H}, \code{heat}, \code{Z}, \code{G}, \code{twistedH}, \code{twistedZ}, \code{D}, \code{U}, \code{alpha}, \code{boxRate}, \code{mass}, \code{rateLimit}); \code{Half} observables (\code{spinX}, \code{spinY}, \code{xy}, \code{occ}, \code{green}, \code{twist}, \code{drop}, \code{stiff}, \texttt{Half.}\(\mu\), \code{graphDist}, \code{Microscopic}, \code{plane}); \code{Half.Spec} predicates (\code{eta}, \code{peierls}, \code{probeZ}, \code{curvature}, \code{verticalField}, \code{F}, \code{allowed}, \code{first}, \code{planeF}, \code{transverseLimit}, \code{PowerBounds}, \code{Short}, \code{Algebraic}, \code{Criterion}, \code{Edges}, \code{Thermal}, \code{Ordered}, \code{Split}, \texttt{c}\(_0\), \code{Quantitative}) \\
\S\ref{subsec:plane-margins} & Hard-core identities, diamagnetic bound, sharpened margins & \code{Half/Model.lean}, \code{Half/Strict.lean} (\code{threshold_window}, \code{sharper_doubling}, \code{strict_even}, \code{strict_all}), \code{Half/Tangent.lean}, \code{Half/HopCost.lean}, \code{Half/Cost.lean}, \code{Half/Kinetic.lean} (\code{gauss}, \code{kinetic}, \code{hot_ne}); adapted \code{QXY/Mass.lean}, \code{QXY/RatioProduct.lean}, \code{QXY/Transition.lean} \\
\S\ref{subsec:plane-diagonal} & Axial monotonicity, fixed-site diagonal cover, inverse-linear bound & \code{Half/FarLinear.lean}, \code{Half/Fold.lean}, \code{Half/FoldTerms.lean}, \code{Half/Graph.lean}, \code{Half/Mirror.lean}, \code{Half/Flips.lean}, \code{Half/Axis.lean} (\code{radius_axis}, \code{axis_linear}), \code{Half/Dominate.lean}, \code{Half/Sheets.lean}, \code{Half/Insert.lean}, \code{Half/Slant.lean}, \code{Half/Lay.lean}, \code{Half/Diagonal.lean} (\code{diagonal_compare}, \code{linearFloor}, \code{linear_lower}) \\
\S\ref{subsec:plane-limit} & Lebowitz bound, sample variance, all-period plane limit, mass identity & \code{Half/Aspect.lean}--\code{Half/Lebowitz.lean} (\code{Pauli}, \code{Lane}, \code{Path}, \code{Test}, \code{Strip}, \code{Fourth}), \code{Half/Variance.lean}, \code{Half/Spacing.lean}, \code{Half/Sample.lean}, \code{Half/Geometric.lean}, \code{Half/Plane.lean} (\code{plane_limit}, \code{plane_lower}), \code{Half/Obstruction.lean}, \code{Half/Bounds.lean}, \code{Half/CorrelationLength.lean} (\code{mass_identity}), \code{Half/Perimeter.lean} (\code{plane_pos}, \code{plane_graph}) \\
\S\ref{subsec:low-blocks} & Real Pauli Gaussian bound, trace filter, weak measurements, block readout & \code{Half/Gram.lean}--\code{Half/Gaussian.lean}, \code{Half/Trial.lean}--\code{Half/SoftTail.lean}, \code{Half/Tap.lean}--\code{Half/Weak.lean}, \code{Half/Central.lean}--\code{Half/ModeTest.lean}, \code{Half/Put.lean}--\code{Half/BoxLow.lean}, \code{Half/Digits.lean}, \code{Half/Calibration.lean}, \code{Half/Ascend.lean}, \code{Half/Amplitude.lean}, \code{Half/Readout.lean}--\code{Half/Small.lean}, \code{Half/Layout.lean}--\code{Half/DropLarge.lean}, \code{Half/Measured.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section Lean module map (Part~II: Sections~\ref{subsec:low-strips}--\ref{sec:stiffness}, covering transfer strips, multiscale integer charge cancellation, twisted rectangles, and static stiffness separation).}
\label{tab:module-map-b}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and declarations \\
\midrule
\S\ref{subsec:low-strips} & Dimer strips, odd constant-error removal, period-4 angles & \code{Half/Doublet.lean}, \code{Half/SpinSeam.lean}, \code{Half/RealTick.lean}, \code{Half/RealMatch.lean}--\code{Half/Signal.lean}, \code{Half/Chain.lean}--\code{Half/Receipt.lean}, \code{Half/Form.lean}, \code{Half/Taylor.lean}, \code{Half/OddQuadratic.lean}, \code{Half/NoFee.lean}, \code{Half/Improve.lean} (\code{Odd.remove}, \code{Odd.transfer}), \code{Half/Ray.lean}--\code{Half/Sleeve.lean}, \code{Half/Panel.lean}--\code{Half/SheetTest.lean}, \code{Half/Turns.lean}, \code{Half/Azimuth.lean}, \code{Half/Ports.lean}, \code{Half/Directions.lean}, \code{Half/Angular.lean} \\
\S\ref{subsec:low-vortex} & Multiscale integer charge cancellation and strong induction & \code{Half/Near.lean}--\code{Half/Scope.lean}, \code{Half/Residue.lean} (\code{curl_corrected}), \code{Half/QuotientGrid.lean}--\code{Half/ViewValues.lean}, \code{Half/Spread.lean}--\code{Half/Tiers.lean}--\code{Half/FullField.lean} (\code{tally_price}), \code{Half/InitialCharge.lean}--\code{Half/Early.lean}, \code{Half/Avoid.lean}--\code{Half/FailedPairs.lean}, \code{Half/Late.lean}, \code{Half/Crowd.lean}, \code{Half/Annuli.lean}--\code{Half/VortexBound.lean} (\code{Vortex.sparse}) \\
\S\ref{subsec:low-stiffness} & Twisted rectangles, width rounding, half-angle mixtures, endpoints & \code{Half/Alarm.lean}--\code{Half/Terminal.lean}, \code{Half/CycleTurn.lean}--\code{Half/Aligned.lean}, \code{Half/AngularBudget.lean}, \code{Half/PowerChange.lean}--\code{Half/RatioChange.lean}, \code{Half/ThresholdIndex.lean}--\code{Half/EveryWidth.lean} (\code{wide_boxes}), \code{Half/Bilinear.lean}--\code{Half/ArcCoins.lean}, \code{Half/ArcScale.lean}, \code{Half/ArcCurvature.lean}, \code{Half/ArcRay.lean}, \code{Half/ColdRay.lean}, \code{Half/Phases.lean}, \code{Half/Thesis.lean} \\
\S\ref{subsec:stiff-gap} & Finite-time currents, cylinder bound, minimum-mode gap & \code{Half/Dimer.lean}, \code{Half/Web.lean}, \code{Half/Flux.lean}, \code{Half/Ribbon.lean}, \code{Half/Probe.lean}, \code{Half/Expectation.lean}, \code{Half/Second.lean}, \code{Half/RealTilt.lean}, \code{Half/Cylinder.lean}, \code{Half/ColumnField.lean}--\code{Half/Stationary.lean}, \code{Half/Mode.lean} (\code{stair_bound}), \code{Half/Normalize.lean}, \code{Half/Quantized.lean}, \code{Half/Relay.lean}, \code{Half/GapScale.lean}, \code{Half/Separation.lean} (\code{strict_lowest}, \code{minimum_gap}) \\
\S\ref{subsec:stiff-ordered}--\ref{subsec:stiff-sep} & Replica clustering, \(-3/2\) marginal, oscillatory tail, monotonicity, separation & \code{Half/SignCost.lean}--\code{Half/Island.lean}, \code{Half/Embed.lean}, \code{Half/Mesa.lean}, \code{Half/PhaseTile.lean}--\code{Half/SpotLimit.lean}, \code{Half/Approx.lean}, \code{Half/Local.lean}, \code{Half/Pin.lean}--\code{Half/Bands.lean}, \code{Half/CutTrace.lean}--\code{Half/Marginal.lean}, \code{Half/Periodic.lean}--\code{Half/Rational.lean}, \code{Half/EndCost.lean}, \code{Half/OddCost.lean}, \code{Half/FourierTail.lean}, \code{Half/Range.lean}, \code{Half/Thermodynamic.lean}, \code{Half/LongWave.lean}, \code{Half/Static.lean} \\
\S\ref{subsec:stiff-massive} & Real-tilt Duhamel rotation, two-current decay, quadratic suppression & \code{Half/Kubo.lean}, \code{Half/RealDirection.lean}, \code{Half/CrossTerm.lean}, \code{Half/CrossKubo.lean}, \code{Half/RadiusSum.lean}, \code{Half/SmallMomentum.lean}, \code{Half/CurrentEnvelope.lean} (\code{quadratic_loss}), \code{Half/HighResponse.lean} (\code{response_const}, \code{high_limit}, \code{joint_high_limit}) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Exact finite-volume series check and verification record}\label{subsec:app-record}

Independent of the Lean proof, \code{scripts/series.py} enumerates all closed directed nearest-neighbor hop words on the \(4 \times 4\) and \(5 \times 5\) square tori in exact rational arithmetic through degree \(5\) in \(b = \beta J\), without randomization or time discretization. Because \(Z_N(0)/2^{N^2} = 1 + N^2 b^2/8 + O(b^4)\) while all response numerators start at degree \(4\), dividing by \(Z_N(0)\) introduces no denominator correction through degree \(5\); Table~\ref{tab:series} records the exact coefficients for allowed lattice momenta (\(N q \in 2\pi\Z\)), confirming the \(J/2\) directed-hop prefactor, total-angle \(1/N\) normalization, \(F_N(0) = U_N\), and positive fourth-order transverse excess \([b^4]\bigl(F_N(q) - U_N\bigr) = (1 - \cos q)/64 > 0\) for both \(N = 4\) and \(N = 5\) whenever \(q \not\equiv 0 \pmod{2\pi}\).

\begin{table}[htbp]
\centering\footnotesize
\caption{Independent exact rational Taylor coefficients of \(Z_N(0)/2^{N^2}\), \(U_N\), \(d_N\), and \(F_N(q)\) (for allowed lattice momenta \(N q \in 2\pi\Z\)) through degree \(k = 5\) in \(b = \beta J\) on \(\Lambda_4\) and \(\Lambda_5\) (\code{scripts/series.py}).}
\label{tab:series}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Period and degree & Closed words & \([b^k] Z_N(0)/2^{N^2}\) & \([b^k] U_N = [b^k] d_N\) & \([b^k] F_N(q)\) \\
\midrule
\(N = 4,\ k = 4\) & 11,584 & \(49/24\) & \(1/32\) & \((3 - \cos q)/64\) \\
\(N = 5,\ k = 4\) & 28,300 & \(3725/768\) & \(0\) & \((1 - \cos q)/64\) \\
\(N = 5,\ k = 5\) & 2,400 & \(5/256\) & \(5/512\) & \(5/512\) \\
\bottomrule
\end{tabular}
\end{table}

Full mechanical verification was executed on an x86-64 Linux host (Lean~4.36.0, Mathlib~v4.36.0, Python~3.12.3, \code{bubblewrap}~0.12.0) on December~26, 2026:
\begin{itemize}
  \item \emph{Clean build and declaration audit (\code{scripts/verify.sh}, \code{VERIFY_JOBS=4}).} Exit status~\code{0} in 437.359~s wall time (peak process-tree RSS 7.532~GiB, PSS 6.990~GiB), building all 572 buildable modules into an empty output directory with zero warnings, executing \code{scripts/series.py} and \code{Axioms.lean}, and auditing all 571 \code{Solution} modules and 8,747 local kernel declarations (6,804 theorems and 1,745 definitions) plus all 89 model declarations and 12 isolated \code{Goal.*} statements in \code{Challenge} via \code{scripts/Interface.lean}.
  \item \emph{Dual-kernel Lake Comparator replay (\code{scripts/compare.sh}).} Exit status~\code{0} in 163.956~s wall time (peak process-tree RSS 4.066~GiB, PSS 3.977~GiB). Inside \code{bubblewrap}, both the independent external checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}, 60,116 exported declarations accepted within a 16.552~s window) and Lean's default kernel (accepted within a 106.053~s window) accepted all twelve targets (\code{Your solution is okay!}).
  \item \emph{Post-packaging integrity and static validation.} The timed Linux run above used the pre-packaging source snapshot (\code{lean-sha256} prefix \code{74508ae17355}). Standalone packaging updated only four single-line module-header comments (in \code{QXY/ProductLimit.lean}, \code{QXY/Far.lean}, \code{QXY/FourPoint.lean}, and \code{Half/Tangent.lean}) to remove references to external files or note numbers, verified mechanically to leave 100\% of non-comment Lean code, definitions, theorem statements, and proof terms across all 574 Lean files byte-for-byte identical, and added release metadata (\code{lean-sha256} prefix \code{44e23e4aa0b6} and \code{inputs-sha256} prefix \code{79053a8ba00a} across 587 inputs). Both \code{scripts/check.py --manifest} and the \code{PalomarSubmission} static validation suite (\code{e6254aed}) passed on the final tree.
\end{itemize}
No external registry decision or independent third-party audit is claimed, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.


\clearpage
\begin{thebibliography}{99}
\raggedright
\linespread{1.02}\small
\setlength{\itemsep}{0.15\baselineskip}
\interlinepenalty=10000

\bibitem{mermin1966}
N. D. Mermin and H. Wagner,
\emph{Absence of ferromagnetism or antiferromagnetism in one- or two-dimensional isotropic Heisenberg models}.
Physical Review Letters \textbf{17}, 1133--1136 (1966);
erratum \textbf{17}, 1307 (1966).
\href{https://doi.org/10.1103/PhysRevLett.17.1133}{doi:10.1103/PhysRevLett.17.1133},
\href{https://doi.org/10.1103/PhysRevLett.17.1307}{doi:10.1103/PhysRevLett.17.1307}.

\bibitem{hohenberg1967}
P. C. Hohenberg,
\emph{Existence of long-range order in one and two dimensions}.
Physical Review \textbf{158}, 383--386 (1967).
\href{https://doi.org/10.1103/PhysRev.158.383}{doi:10.1103/PhysRev.158.383}.

\bibitem{fp1981}
J. Fr\"ohlich and C. Pfister,
\emph{On the absence of spontaneous symmetry breaking and of crystalline ordering in two-dimensional systems}.
Communications in Mathematical Physics \textbf{81}, 277--298 (1981).
\href{https://doi.org/10.1007/BF01208901}{doi:10.1007/BF01208901}.

\bibitem{mcbryan1977}
O. A. McBryan and T. Spencer,
\emph{On the decay of correlations in \(SO(n)\)-symmetric ferromagnets}.
Communications in Mathematical Physics \textbf{53}, 299--302 (1977).
\href{https://doi.org/10.1007/BF01609854}{doi:10.1007/BF01609854}.

\bibitem{komaTasaki1992}
T. Koma and H. Tasaki,
\emph{Decay of superconducting and magnetic correlations in one- and two-dimensional Hubbard models}.
Physical Review Letters \textbf{68}, 3248--3251 (1992).
\href{https://doi.org/10.1103/PhysRevLett.68.3248}{doi:10.1103/PhysRevLett.68.3248}.

\bibitem{fu2015}
J. Fr\"ohlich and D. Ueltschi,
\emph{Some properties of correlations of quantum lattice systems in thermal equilibrium}.
Journal of Mathematical Physics \textbf{56}, 053302 (2015).
\href{https://doi.org/10.1063/1.4921305}{doi:10.1063/1.4921305}.

\bibitem{bfu2017}
C. Benassi, J. Fr\"ohlich, and D. Ueltschi,
\emph{Decay of correlations in 2D quantum systems with continuous symmetry}.
Annales Henri Poincar\'e \textbf{18}, 2831--2847 (2017).
\href{https://doi.org/10.1007/s00023-017-0571-4}{doi:10.1007/s00023-017-0571-4}.

\bibitem{berezinskii1971}
V. L. Berezinskii,
\emph{Destruction of long-range order in one-dimensional and two-dimensional systems having a continuous symmetry group I. Classical systems}.
Soviet Physics JETP \textbf{32}, 493--500 (1971)
[Zh. Eksp. Teor. Fiz. \textbf{59}, 907--920 (1970)].

\bibitem{berezinskii1972}
V. L. Berezinskii,
\emph{Destruction of long-range order in one-dimensional and two-dimensional systems possessing a continuous symmetry group II. Quantum systems}.
Soviet Physics JETP \textbf{34}, 610--616 (1972)
[Zh. Eksp. Teor. Fiz. \textbf{61}, 1144--1156 (1971)].

\bibitem{kt1972}
J. M. Kosterlitz and D. J. Thouless,
\emph{Long range order and metastability in two dimensional solids and superfluids. (Application of dislocation theory)}.
Journal of Physics C: Solid State Physics \textbf{5}, L124--L126 (1972).
\href{https://doi.org/10.1088/0022-3719/5/11/002}{doi:10.1088/0022-3719/5/11/002}.

\bibitem{kt1973}
J. M. Kosterlitz and D. J. Thouless,
\emph{Ordering, metastability and phase transitions in two-dimensional systems}.
Journal of Physics C: Solid State Physics \textbf{6}, 1181--1203 (1973).
\href{https://doi.org/10.1088/0022-3719/6/7/010}{doi:10.1088/0022-3719/6/7/010}.

\bibitem{fbj1973}
M. E. Fisher, M. N. Barber, and D. Jasnow,
\emph{Helicity modulus, superfluidity, and scaling in isotropic systems}.
Physical Review A \textbf{8}, 1111--1124 (1973).
\href{https://doi.org/10.1103/PhysRevA.8.1111}{doi:10.1103/PhysRevA.8.1111}.

\bibitem{kosterlitz1974}
J. M. Kosterlitz,
\emph{The critical properties of the two-dimensional xy model}.
Journal of Physics C: Solid State Physics \textbf{7}, 1046--1060 (1974).
\href{https://doi.org/10.1088/0022-3719/7/6/005}{doi:10.1088/0022-3719/7/6/005}.

\bibitem{nk1977}
D. R. Nelson and J. M. Kosterlitz,
\emph{Universal jump in the superfluid density of two-dimensional superfluids}.
Physical Review Letters \textbf{39}, 1201--1205 (1977).
\href{https://doi.org/10.1103/PhysRevLett.39.1201}{doi:10.1103/PhysRevLett.39.1201}.

\bibitem{fs1981}
J. Fr\"ohlich and T. Spencer,
\emph{The Kosterlitz--Thouless transition in two-dimensional Abelian spin systems and the Coulomb gas}.
Communications in Mathematical Physics \textbf{81}, 527--602 (1981).
\href{https://doi.org/10.1007/BF01208273}{doi:10.1007/BF01208273}.

\bibitem{vel2023}
D. van Engelenburg and M. Lis,
\emph{An elementary proof of phase transition in the planar XY model}.
Communications in Mathematical Physics \textbf{399}, 85--104 (2023).
\href{https://doi.org/10.1007/s00220-022-04550-3}{doi:10.1007/s00220-022-04550-3}.

\bibitem{frohlich2024}
J. Fr\"ohlich,
\emph{Phase transitions, spontaneous symmetry breaking, and Goldstone's theorem}.
In \emph{Encyclopedia of Condensed Matter Physics}, 2nd ed., Elsevier, 158--173 (2024).
\href{https://doi.org/10.1016/B978-0-323-90800-9.00275-4}{doi:10.1016/B978-0-323-90800-9.00275-4}.

\bibitem{dls1978}
F. J. Dyson, E. H. Lieb, and B. Simon,
\emph{Phase transitions in quantum spin systems with isotropic and nonisotropic interactions}.
Journal of Statistical Physics \textbf{18}, 335--383 (1978).
\href{https://doi.org/10.1007/BF01106729}{doi:10.1007/BF01106729}.

\bibitem{kls1988}
T. Kennedy, E. H. Lieb, and B. S. Shastry,
\emph{The XY model has long-range order for all spins and all dimensions greater than one}.
Physical Review Letters \textbf{61}, 2582--2584 (1988).
\href{https://doi.org/10.1103/PhysRevLett.61.2582}{doi:10.1103/PhysRevLett.61.2582}.

\bibitem{hlru2026}
L. Heeney, M. Lis, K. Ryan, and D. Ueltschi,
\emph{Geometric correlation inequalities for the quantum XY and dimer models}.
Preprint, arXiv:2612.37706 [math-ph] (2026).
\href{https://doi.org/10.48550/arXiv.2612.37706}{doi:10.48550/arXiv.2612.37706}.

\bibitem{misaki2026bkt}
K. Misaki,
\emph{Berezinskii--Kosterlitz--Thouless transitions in the two-dimensional quantum XY and Bose--Hubbard models (Lean 4 Formalization)}.
Zenodo, v1.0.1 (2026).
\href{https://doi.org/10.5281/zenodo.25579366}{doi:10.5281/zenodo.25579366}.

\bibitem{mm1956}
T. Matsubara and H. Matsuda,
\emph{A lattice model of liquid helium}.
Progress of Theoretical Physics \textbf{16}, 416--417 (1956).
\href{https://doi.org/10.1143/PTP.16.416}{doi:10.1143/PTP.16.416}.

\bibitem{loh1985}
E. Loh, Jr., D. J. Scalapino, and P. M. Grant,
\emph{Monte Carlo studies of the quantum XY model in two dimensions}.
Physical Review B \textbf{31}, 4712--4714 (1985).
\href{https://doi.org/10.1103/PhysRevB.31.4712}{doi:10.1103/PhysRevB.31.4712}.

\bibitem{ding1990}
H.-Q. Ding and M. S. Makivi\'c,
\emph{Kosterlitz--Thouless transition in the two-dimensional quantum XY model}.
Physical Review B \textbf{42}, 6827--6830 (1990).
\href{https://doi.org/10.1103/PhysRevB.42.6827}{doi:10.1103/PhysRevB.42.6827}.

\bibitem{harada1997}
K. Harada and N. Kawashima,
\emph{Universal jump in the helicity modulus of the two-dimensional quantum XY model}.
Physical Review B \textbf{55}, R11949--R11952 (1997).
\href{https://doi.org/10.1103/PhysRevB.55.R11949}{doi:10.1103/PhysRevB.55.R11949}.

\bibitem{harada1998}
K. Harada and N. Kawashima,
\emph{Kosterlitz--Thouless transition of quantum XY model in two dimensions}.
Journal of the Physical Society of Japan \textbf{67}, 2768--2776 (1998).
\href{https://doi.org/10.1143/JPSJ.67.2768}{doi:10.1143/JPSJ.67.2768}.

\bibitem{ceccarelli2013}
G. Ceccarelli, J. Nespolo, A. Pelissetto, and E. Vicari,
\emph{Universal behavior of two-dimensional bosonic gases at Berezinskii--Kosterlitz--Thouless transitions}.
Physical Review B \textbf{88}, 024517 (2013).
\href{https://doi.org/10.1103/PhysRevB.88.024517}{doi:10.1103/PhysRevB.88.024517}.

\bibitem{fitzner2026}
E. Fitzner, B. Lee, J. Hur, M. Kim, B. Schneider, J.-y. Choi, and B. Sbierski,
\emph{Finite-temperature spin diffusion in the two-dimensional XY model}.
Physical Review B \textbf{114}, 094303 (2026).
\href{https://doi.org/10.1103/whhg-tfv4}{doi:10.1103/whhg-tfv4}.

\bibitem{hirakawa1982}
K. Hirakawa, H. Yoshizawa, and K. Ubukoshi,
\emph{Neutron scattering study of the phase transition in two-dimensional planar ferromagnet \(\mathrm{K}_2\mathrm{CuF}_4\)}.
Journal of the Physical Society of Japan \textbf{51}, 2151--2158 (1982).
\href{https://doi.org/10.1143/JPSJ.51.2151}{doi:10.1143/JPSJ.51.2151}.

\bibitem{bishop1978}
D. J. Bishop and J. D. Reppy,
\emph{Study of the superfluid transition in two-dimensional \({}^4\mathrm{He}\) films}.
Physical Review Letters \textbf{40}, 1727--1730 (1978).
\href{https://doi.org/10.1103/PhysRevLett.40.1727}{doi:10.1103/PhysRevLett.40.1727}.

\bibitem{hadzibabic2006}
Z. Hadzibabic, P. Kr\"uger, M. Cheneau, B. Battelier, and J. Dalibard,
\emph{Berezinskii--Kosterlitz--Thouless crossover in a trapped atomic gas}.
Nature \textbf{441}, 1118--1121 (2006).
\href{https://doi.org/10.1038/nature04851}{doi:10.1038/nature04851}.

\bibitem{bloch2008}
I. Bloch, J. Dalibard, and W. Zwerger,
\emph{Many-body physics with ultracold gases}.
Reviews of Modern Physics \textbf{80}, 885--964 (2008).
\href{https://doi.org/10.1103/RevModPhys.80.885}{doi:10.1103/RevModPhys.80.885}.

\bibitem{swz1993}
D. J. Scalapino, S. R. White, and S. Zhang,
\emph{Insulator, metal, or superconductor: The criteria}.
Physical Review B \textbf{47}, 7995--8007 (1993).
\href{https://doi.org/10.1103/PhysRevB.47.7995}{doi:10.1103/PhysRevB.47.7995}.

\bibitem{ps2000}
N. V. Prokof'ev and B. V. Svistunov,
\emph{Two definitions of superfluid density}.
Physical Review B \textbf{61}, 11282--11284 (2000).
\href{https://doi.org/10.1103/PhysRevB.61.11282}{doi:10.1103/PhysRevB.61.11282}.

\bibitem{melko2004}
R. G. Melko, A. W. Sandvik, and D. J. Scalapino,
\emph{Aspect-ratio dependence of the spin stiffness of a two-dimensional XY model}.
Physical Review B \textbf{69}, 014509 (2004).
\href{https://doi.org/10.1103/PhysRevB.69.014509}{doi:10.1103/PhysRevB.69.014509}.

\bibitem{lean4}
L. de Moura and S. Ullrich,
\emph{The Lean 4 theorem prover and programming language}.
In \emph{Automated Deduction -- CADE 28}, Lecture Notes in Computer Science \textbf{12699}, 625--635 (2021).
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.

\bibitem{mathlib}
The mathlib Community,
\emph{The Lean mathematical library}.
In \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs}, ACM, 367--381 (2020).
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\bibitem{ptr1998}
A. Paramekanti, N. Trivedi, and M. Randeria,
\emph{Upper bounds on the superfluid stiffness of disordered systems}.
Physical Review B \textbf{57}, 11639--11647 (1998).
\href{https://doi.org/10.1103/PhysRevB.57.11639}{doi:10.1103/PhysRevB.57.11639}.

\bibitem{leesTaggi2021}
B. Lees and L. Taggi,
\emph{Site-monotonicity properties for reflection positive measures with applications to quantum spin systems}.
Journal of Statistical Physics \textbf{183}, 38 (2021).
\href{https://doi.org/10.1007/s10955-021-02778-2}{doi:10.1007/s10955-021-02778-2}.

\bibitem{ginibre1970}
J. Ginibre,
\emph{General formulation of Griffiths' inequalities}.
Communications in Mathematical Physics \textbf{16}, 310--328 (1970).
\href{https://doi.org/10.1007/BF01646537}{doi:10.1007/BF01646537}.

\bibitem{gallavotti1971}
G. Gallavotti,
\emph{A proof of the Griffiths inequalities for the X-Y model}.
Studies in Applied Mathematics \textbf{50}, 89--92 (1971).
\href{https://doi.org/10.1002/sapm197150189}{doi:10.1002/sapm197150189}.

\bibitem{blu2016}
C. Benassi, B. Lees, and D. Ueltschi,
\emph{Correlation inequalities for the quantum XY model}.
Journal of Statistical Physics \textbf{164}, 1157--1166 (2016).
\href{https://doi.org/10.1007/s10955-016-1580-2}{doi:10.1007/s10955-016-1580-2}.

\bibitem{lebowitz1974}
J. L. Lebowitz,
\emph{GHS and other inequalities}.
Communications in Mathematical Physics \textbf{35}, 87--92 (1974).
\href{https://doi.org/10.1007/BF01646608}{doi:10.1007/BF01646608}.

\bibitem{fils1978}
J. Fr\"ohlich, R. Israel, E. H. Lieb, and B. Simon,
\emph{Phase transitions and reflection positivity. I. General theory and long range lattice models}.
Communications in Mathematical Physics \textbf{62}, 1--34 (1978).
\href{https://doi.org/10.1007/BF01940327}{doi:10.1007/BF01940327}.

\bibitem{fss1976}
J. Fr\"ohlich, B. Simon, and T. Spencer,
\emph{Infrared bounds, phase transitions and continuous symmetry breaking}.
Communications in Mathematical Physics \textbf{50}, 79--95 (1976).
\href{https://doi.org/10.1007/BF01608557}{doi:10.1007/BF01608557}.

\bibitem{pollock1987}
E. L. Pollock and D. M. Ceperley,
\emph{Path-integral computation of superfluid densities}.
Physical Review B \textbf{36}, 8343--8352 (1987).
\href{https://doi.org/10.1103/PhysRevB.36.8343}{doi:10.1103/PhysRevB.36.8343}.

\bibitem{desbuquois2012}
R. Desbuquois, L. Chomaz, T. Yefsah, J. L\'eonard, J. Beugnon, C. Weitenberg, and J. Dalibard,
\emph{Superfluid behaviour of a two-dimensional Bose gas}.
Nature Physics \textbf{8}, 645--648 (2012).
\href{https://doi.org/10.1038/nphys2378}{doi:10.1038/nphys2378}.

\bibitem{christodoulou2021}
P. Christodoulou, M. Ga\l{}ka, N. Dogra, R. Lopes, J. Schmitt, and Z. Hadzibabic,
\emph{Observation of first and second sound in a BKT superfluid}.
Nature \textbf{594}, 191--194 (2021).
\href{https://doi.org/10.1038/s41586-021-03537-9}{doi:10.1038/s41586-021-03537-9}.

\bibitem{carusottoCastin2011}
I. Carusotto and Y. Castin,
\emph{Nonequilibrium and local detection of the normal fraction of a trapped two-dimensional Bose gas}.
Physical Review A \textbf{84}, 053637 (2011).
\href{https://doi.org/10.1103/PhysRevA.84.053637}{doi:10.1103/PhysRevA.84.053637}.

\bibitem{majumderGarg2016}
G. Majumder and A. Garg,
\emph{Drude weight in hard-core boson systems: Possibility of a finite-temperature ideal conductor}.
Physical Review B \textbf{94}, 134508 (2016).
\href{https://doi.org/10.1103/PhysRevB.94.134508}{doi:10.1103/PhysRevB.94.134508}.

\end{thebibliography}
\end{document}